\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{alltt}
\usepackage{microtype,enumitem,fancyvrb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\setlist[enumerate]{leftmargin=2em,label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cU}{\mathcal U}
\newcommand{\cT}{\mathcal T}
\newcommand{\cA}{\mathcal A}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\tm}{\mu_{\mathrm{tr}}}
\newcommand{\fail}{\mathcal F}
\newcommand{\ep}{\E_{\mathrm P}}
\newcommand{\key}[1]{\texttt{#1}}

\allowdisplaybreaks[1]
\title[Saturated lattice sphere packings]{Saturated lattice sphere packings\\ in high dimensions}
\author{Zhichen Zhou}
\address{Department of Mathematics, Stockholm University}
\email{zhichen.zhou@math.su.se}
\date{31 December 2026}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\N}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{039B}{\ensuremath{\Lambda}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\Z}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\R}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\begin{document}
\begin{abstract}
Every sufficiently large dimension admits a saturated lattice sphere packing.
\end{abstract}
\maketitle

\section{Introduction}

Let $n\ge1$ be an integer and let $r>0$. A \emph{sphere packing} in $\R^n$ with centre set $X\subset\R^n$ consists of the closed balls of radius $r$ centred at the points of $X$, with pairwise disjoint interiors. Writing $|\,\cdot\,|$ for Euclidean length, the packing condition is
\[
 |u-v|\ge 2r\qquad\text{for all distinct }u,v\in X.
\]
Let $x\in\R^n$ be the proposed centre of an additional ball of radius $r$. We can add the ball exactly when $|x-v|\ge2r$ for every $v\in X$. Equality allows the two balls to touch. The packing is \emph{saturated} if no such centre exists, or equivalently if
\[
 \text{for every }x\in\R^n\text{ there exists }v\in X
 \text{ such that }|x-v|<2r.
\]

We ask whether a sphere packing can be saturated in high dimensions when the centres form a lattice. A \emph{full-rank lattice} in $\R^n$ is a discrete additive subgroup whose real span is $\R^n$. In testing saturation, the proposed centre may lie anywhere in $\R^n$, even when the original centres form a lattice.

For $r=1/2$ both conditions concern distances from one. We construct a lattice for which even the separation inequality is strict. We state the result for a $\Z$-submodule of $\R^n$, that is, an additive subgroup. The two distance conditions will imply discreteness and full rank.

\begin{theorem}[Strict separation and covering]\label{thm:main}
There is a natural number $N$ such that for every natural number $n\ge N$ there is a $\Z$-submodule $\Lambda$ of $\R^n$ with both of the following properties.
\begin{enumerate}
\item For every $v\in\Lambda$ with $v\ne0$, one has $1<|v|$.
\item For every $x\in\R^n$ there is a $v\in\Lambda$ with $|x-v|<1$.
\end{enumerate}
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:centred}, page~\pageref{proof:main}.}
\end{theorem}

To see why the same subgroup $\Lambda$ defines a lattice sphere packing, take distinct $u,v\in\Lambda$. Since $u-v\in\Lambda\setminus\{0\}$, condition~(i) gives $|u-v|>1$. Thus $\Lambda$ is discrete. If the real span of $\Lambda$ were proper, a unit vector $x$ perpendicular to the span would satisfy $|x-v|^2=1+|v|^2\ge1$ for every $v\in\Lambda$, contradicting~(ii). Hence $\Lambda$ is a full-rank lattice. Condition~(ii) says exactly that the packing of radius $1/2$ is saturated.

For a full-rank lattice $L\subset\R^n$, define the \emph{first minimum} $\lambda_1(L)$ and the \emph{covering radius} $R(L)$ by
\[
 \lambda_1(L)=\min_{v\in L\setminus\{0\}}|v|,
 \qquad R(L)=\sup_{x\in\R^n}\min_{v\in L}|x-v|.
\]
Both extrema are attained. Discreteness at zero and closure under subtraction give a uniform positive lower bound for the distance between distinct lattice points. Consequently every bounded ball contains only finitely many points of $L$. This proves existence of a shortest nonzero vector and of a nearest lattice point to each $x$. The function $x\mapsto\min_{v\in L}|x-v|$ is $1$-Lipschitz by the triangle inequality and invariant under translations by $L$. Choose $n$ linearly independent vectors in $L$. Subtracting integer multiples of these vectors moves every $x$ into their closed fundamental parallelepiped, where the continuous distance function attains its maximum.

In particular, Theorem~\ref{thm:main} is equivalent to the existence, for every sufficiently large $n$, of a full-rank lattice $\Lambda\subset\R^n$ with
\begin{equation}\label{eq:gap}
 R(\Lambda)<1<\lambda_1(\Lambda).
\end{equation}
For an arbitrary radius $r>0$, the lattice $L$ gives a saturated sphere packing exactly when $R(L)<2r\le\lambda_1(L)$. This criterion suggests a quantity independent of scale.

\begin{theorem}[Saturation]\label{cor:sat}
For every sufficiently large integer $n$ there exists a saturated lattice sphere packing in $\R^n$. Equivalently, the simultaneous packing and covering constant
\[
 \gamma_n=\inf_L\frac{2R(L)}{\lambda_1(L)}
\]
satisfies $\gamma_n<2$ for all sufficiently large $n$. The infimum runs over full-rank lattices $L\subset\R^n$.
\end{theorem}
\begin{proof}
Fix $n$. If $L$ gives a saturated sphere packing of radius $r$, then $R(L)<2r\le\lambda_1(L)$, so $\gamma_n\le2R(L)/\lambda_1(L)<2$. Conversely, if $\gamma_n<2$, some full-rank lattice $L$ has $2R(L)/\lambda_1(L)<2$, since otherwise the infimum would be at least two. Taking $r=\lambda_1(L)/2$ gives a saturated sphere packing. For every sufficiently large $n$, the lattice in~\eqref{eq:gap} satisfies the required strict ratio bound.
\end{proof}

The boundary case occurs already in $\R^4$. For $L=\Z^4$ the first minimum is one. Rounding the four coordinates of any point to the nearest integers gives a lattice point at distance at most one. The point $x=(1/2,1/2,1/2,1/2)$ is at distance exactly one from each of the sixteen vertices of the unit cube and at least one from every other lattice point. Thus $R(L)=\lambda_1(L)=1$. An additional ball of radius $1/2$ centred at $x$ touches all sixteen vertex balls, so the packing is not saturated.

Butler~\cite{Butler} proved $\gamma_n\le 2+o(1)$. The error term alone does not imply a strict upper bound below two. Schürmann and Vallentin~\cite[Problem~4.1]{SV} asked whether there exists even one dimension with $\gamma_n\ge2$. Theorem~\ref{cor:sat} leaves only finitely many dimensions in question. Our proof gives no explicit threshold.

\subsection{The idea of the proof}
For a lattice sphere packing, the ability to add one ball has a useful consequence. Suppose $L$ is the lattice of centres, $r$ is the radius and $x\in\R^n$ satisfies $|x-v|\ge2r$ for all $v\in L$. We can add balls at \emph{every} point of $x+L$ simultaneously. For $u,v\in L$ the cross-distance is $|x+u-v|=|x-(v-u)|\ge2r$, and distances within $x+L$ equal the corresponding distances within $L$. The two disjoint sets of centres have the same density, so the enlarged packing has twice the original density.

Our construction must rule out every such translate. Cohn~\cite[p.~2425]{Cohn} discusses the difficulty of controlling many possible gaps with the $n(n+1)/2$ coefficients of a quadratic form. The two conditions in Theorem~\ref{thm:main} involve different quantifiers. For separation, every nonzero lattice vector must remain longer than one. For covering, given a target $x$, only one displacement $v-x$ with $v$ in the lattice needs to be shorter than one.

We start with a lattice $L_0$ and change the squared length of a vector $w$ from $|w|^2$ to $w^\top Qw$, where $Q$ is a positive definite symmetric matrix. The linear map $Q^{1/2}$ then converts the new lengths to Euclidean lengths. The first change increases the lengths of the shortest lattice vectors. The second change is random and preserves the lengths of a larger list of lattice vectors, which we call protected. Each prescribed squared length imposes one linear equation on the entries of $Q$.

For covering, we construct several possible displacements for a target. A displacement nearly parallel to a protected vector may have little freedom to change length. In the range of lengths used in Section~\ref{sec:geometry}, adding or subtracting that protected vector then gives a short displacement to another lattice point. Otherwise an orthogonal projection estimate supplies a lower bound on the variance of the random change in squared length. Concentration bounds the probability that none of the available displacements becomes short enough.

The constrained changes of form are related to Klartag's evolving ellipsoid~\cite{Klartag}. Here we fix all the constraints before drawing the second form. To complete the covering we use a few extra coordinates and binary choices, following ideas of Rogers~\cite{RogersCover} and Li and Liu~\cite{LiLiu}.

Lemma~\ref{prop:input} specifies the two lists of vectors needed in Section~\ref{sec:geometry}. Sections~\ref{sec:comparison} and~\ref{sec:gram} develop the probabilistic estimates. Sections~\ref{sec:translated} and~\ref{sec:centred} use them to produce both lists from one congruence.

\medskip
\noindent\textit{AI disclosure.} ChatGPT and Codex generated the manuscript and verification materials. Lean checks the main theorem and all dependencies of its formal proof. Appendix~\ref{sec:lean} describes how this proof relates to the paper. The \href{https://github.com/zhouzhichen142857-ops/saturated-lattice-sphere-packings}{project repository} contains the interactive reader, the mathematical graph and the Lean sources.

\section{Two lists of vectors}\label{sec:lists}

A lattice vector and a displacement from a target point play different roles. Separation requires a lower bound for every nonzero lattice vector. Covering requires an upper bound for just one displacement from each target. We encode both tasks by the same congruence. The centred list records vectors that could become too short. The translated lists supply candidates for covering. Lemma~\ref{prop:input} collects the conditions on these lists that the geometric argument will use.

\begin{definition}[Dimensions and scales]\label{blk:Scale}
Fix a sufficiently large integer $n$. We decompose $\R^n=\R^d\times\R^m$ into horizontal and vertical coordinates. All logarithms are natural unless the base is indicated. Define
\begin{equation}\label{eq:par}
\begin{gathered}
 m=\lceil 8\log_2\log n\rceil,\qquad d=n-m,\qquad
 \ell=\log d,\qquad h=\ell^{1/3},\qquad \delta=\ell^{-3},\\
 V=d^{3/2},\qquad K=\lfloor d/\ell^2\rfloor,\qquad
 \rho=(1+h/d)^{1/2},\qquad \tm=V\rho^d .
\end{gathered}
\end{equation}
\end{definition}

Increasing the squared horizontal radius from $1$ to $1+h/d$ multiplies the horizontal ball volume by $\rho^d$. We need this gain while keeping $m/d$ small compared with $h/d$.

\begin{observation}[Separation of scales]\label{blk:Growth}
The parameters satisfy
\begin{equation}\label{eq:compare}
 m=O(\log\ell)=o(h),\qquad
 V\ell^C=o(\tm)\quad\text{for every fixed $C$},
\end{equation}
Indeed $d/n\to1$, so $m=O(\log\ell)$. Also $d\log\rho=h/2+O(h^2/d)$, and $h/\log\ell\to\infty$. Consequently $\tm=V\exp(h/2+o(1))=d^{3/2+o(1)}$, which grows more slowly than the dimension $d(d+1)/2$ of the space of real symmetric $d\times d$ matrices.
\end{observation}

We choose a horizontal grid for which the volume of the unit ball, divided by the grid cell volume, is $pV$ before imposing a congruence modulo a prime $p$.

\begin{definition}[The congruence lattice]\label{blk:D}
Let $\kappa_d$ denote the volume of the unit ball in $\R^d$. Fix a prime $p$, write $\F_p=\Z/p\Z$, and reduce integer vectors coordinatewise in scalar products over $\F_p$. Define the mesh
\[
 \alpha=\left(\frac{\kappa_d}{pV}\right)^{1/d}.
\]
For $b\in\F_p^d$ and $a\in\F_p^m$ consider the lattice
\begin{equation}\label{eq:lattice}
 L_0=\left\{\left(\alpha v,\frac{z}{\sqrt d}\right)
       \ \middle|\ (v,z)\in\Z^d\times\Z^m,\quad b\cdot v=a\cdot z\pmod p\right\}.
\end{equation}
The group $L_0$ lies in the discrete grid $\alpha\Z^d\times d^{-1/2}\Z^m$ and contains $p$ times that grid, so $L_0$ is a full-rank lattice. We call the integer pair $(v,z)$ a \emph{row} and $z$ its \emph{label}. The lattice vector represented by this row is $(u,z/\sqrt d)$ with horizontal part $u=\alpha v$. Its squared Euclidean length is
\[
                     s=s(v,z)=|u|^2+|z|^2/d.
\]
For a row indexed by $i$ we write $v_i,z_i,u_i,s_i$ for the corresponding quantities. If $b\ne0$, the map $v\mapsto b\cdot v$ from $\Z^d$ to $\F_p$ is onto. Thus every label $z$ occurs. Subtracting one fixed solution of $b\cdot v=a\cdot z$ from all solutions gives exactly the solutions of $b\cdot v=0$. Hence the horizontal parts at label $z$ form a translate of the horizontal lattice at label zero.
\end{definition}

To express a length constraint as a linear equation on matrices, we associate a matrix to each direction.

\begin{definition}[Centred projectors and their Gram matrix]\label{blk:Proj}
For a real symmetric $q\times q$ matrix $D$ and $w\in\R^q$ write $D[w]=w^\top Dw$. Let $I_q$ denote the identity matrix and write $I$ when the size is determined by context. The norm $\norm{\cdot}_{\op}$ is the operator norm induced by the specified Euclidean norms. For an empty list the Gram matrix acts on the zero space and has norm and trace zero.

Let $\cH$ be the space of traceless real symmetric $d$ by $d$ matrices, with inner product $\ip{D}{F}=\tr(DF)$ and norm $\norm{\cdot}_{\mathrm F}$. For $u\ne0$ put
\[
 \widehat u=\frac u{|u|},\qquad
 P_u=\widehat u\,\widehat u^\top-\frac1d I_d.
\]
The matrix $P_u$ is the orthogonal projector onto $\R u$ minus $I_d/d$. Since $\tr D=0$ for $D\in\cH$, we have $\ip{D}{P_u}=\widehat u^\top D\widehat u=D[\widehat u]$. For a finite list indexed by $A$ with nonzero horizontal parts $u_i$, define the Gram matrix of the centred projectors by
\begin{equation}\label{eq:gram}
 \Gamma_A=\big(\ip{P_{u_i}}{P_{u_j}}\big)_{i,j\in A}
          =\big((\widehat u_i\cdot\widehat u_j)^2-1/d\big)_{i,j\in A}.
\end{equation}
\end{definition}

An operator bound on the Gram matrix limits how many lengths a given change of form can alter appreciably.

\begin{lemma}[The adjoint bound]\label{blk:Bes}
An upper bound $\norm{\Gamma_A}_{\op}\le M$ is equivalent to the inequality
\begin{equation}\label{eq:bessel}
             \sum_{i\in A} D[\widehat u_i]^2\le M\norm D_{\mathrm F}^2
                  \qquad(D\in\cH).
\end{equation}
\end{lemma}

\begin{proof}
We compare the optimal constants by writing the Gram matrix as the product of a linear map and its adjoint.

Define $U\colon\R^A\to\cH$ by $Ua=\sum_{i\in A}a_iP_{u_i}$. Then $U^*U=\Gamma_A$ and $(U^*D)_i=D[\widehat u_i]$. The best constant in~\eqref{eq:bessel} is therefore $\norm{U^*}_{\op}^2=\norm{\Gamma_A}_{\op}$.
\end{proof}

For separation we need only one representative of each pair of opposite vectors.

\begin{definition}[The protected and active lists]\label{blk:Centre}
Let $\cU$ consist of the rows $(v,z)$ in~\eqref{eq:lattice} with $v\ne0$, $s\le1+\delta$ and first nonzero coordinate of $v$ negative. This sign convention selects exactly one of $(v,z)$ and $(-v,-z)$. Define the protected list $S$ and the active list $B$ by
\[
 S=\{y\in\cU:d(s_y-1)\le\ell/2\},\qquad
 B=\{y\in\cU:d(s_y-1)\le1\}.
\]
\end{definition}

The distance from the unit sphere determines how much error the first change of form can tolerate.

\begin{definition}[Bands and the off-diagonal sum]\label{blk:Band}
The vectors in $B$ will be lengthened. All the vectors in $S$, including those in $B$, will be protected against the second change of form. For $y\in\cU$ set
\begin{equation}\label{eq:cross}
 j_y=\lfloor\max(0,d(s_y-1))\rfloor,\qquad
 Y_y=\sum_{i\in B\setminus\{y\}}\ip{P_{u_y}}{P_{u_i}}.
\end{equation}
Write $\cU_j=\{y\in\cU:j_y=j\}$.
If $y\in B$, omitting $i=y$ removes the diagonal term $\ip{P_{u_y}}{P_{u_y}}=1-1/d$. If $y\notin B$, the sum runs over all of $B$.
\end{definition}

For covering we keep every candidate in a translate, including opposite vectors if both occur.

\begin{definition}[Good translated residues]\label{blk:Trans}
For $x\in\F_p$ let
\[
 \cT_x=\{v\in\Z^d:0<|\alpha v|<\rho,\ b\cdot v=x\pmod p\}.
\]
For $v\in\cT_x$ the vector $u=\alpha v$ is a \emph{candidate} for the horizontal part of a displacement. We use the entire list of candidates in $\Gamma_{\cT_x}$, without identifying opposite directions. Call $x$ \emph{good} if
\begin{equation}\label{eq:good}
 \abs{\cT_x}\ge\tm/2,\qquad \norm{\Gamma_{\cT_x}-I}_{\op}\le 1/10 .
\end{equation}
A residue failing either inequality is \emph{bad}. Call $x$ \emph{eligible} if $x+a\cdot\beta$ is good for at least one $\beta\in\{0,1\}^m$. Each such binary vector satisfies $|\beta-y|^2/d\le m/d$ for all $y\in[0,1]^m$, since each coordinate difference has absolute value at most one.
\end{definition}

\begin{lemma}[Simultaneous choice of the lists]\label{prop:input}
There is an absolute constant $C$ with the following property. For all sufficiently large $n$ and all sufficiently large primes $p$ depending on $n$, there exist $b\ne0$ and $a$ for which the following assertions hold simultaneously.
\begin{enumerate}
\item\label{item:size} There is no nonzero row of $L_0$ with $v=0$ and $s\le1+\delta$. Moreover
\begin{align}
 |S|&\le d^{9/5},\qquad |B|\le V\ell^C,\qquad
       |\cU_j|\le \exp(3\ell+j+1)\quad (j\ge0),\label{eq:count}\\
 |z_i|^2&\le40\ell,\qquad 1-8\ell/d\le |u_i|^2\le 1+\ell/(2d)
                   \quad(i\in S).\label{eq:thin}
\end{align}
\item\label{item:shape} The following estimates hold for the centred list.
\begin{align}
 \norm{\Gamma_S-I}_{\op}&\le 1/10,\label{eq:centreGram}\\
 \left\|\sum_{i\in J}\widehat u_i\widehat u_i^\top\right\|_{\op}
       &\le 21/20 \qquad (J\subseteq S,\ |J|\le K),\label{eq:small}\\
 |Y_y|&\le(1+j_y)/\ell^2\qquad(y\in\cU).\label{eq:crossbound}
\end{align}
\item\label{item:cover} Except for a set of at most $p\,d^{-4d}$ residues $x$, there is a $\beta\in\{0,1\}^m$ for which $x+a\cdot\beta$ is good.
\end{enumerate}
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:centred}, page~\pageref{proof:input}.}
\end{lemma}

\begin{remark}[Why only small subsets are tested]\label{blk:Trace}
The bound~\eqref{eq:centreGram} concerns vectors in a space of dimension $d(d+1)/2-1$. In~\eqref{eq:small} we are back in $\R^d$. There a bound for the entire list would be impossible once $|S|>21d/20$, by taking traces.
\end{remark}

\section{Two changes of quadratic form}\label{sec:geometry}

Fix coefficients satisfying Lemma~\ref{prop:input}. We seek a positive definite form $Q$ for which every nonzero lattice vector has squared length greater than one and every target admits a displacement of squared length less than one. First we increase the lengths of the innermost rows. A random second change leaves the protected lengths fixed. We then use the same random change for all targets, allowing a small fraction of residues to be covered by their neighbours.

\begin{definition}[The two perturbations]\label{blk:Form}
Fix $b\ne0$ and $a$ as in Lemma~\ref{prop:input}. Take $p$ large enough that $\sqrt d\,\alpha\le d^{-2}$. We shall change squared lengths horizontally by the form $H+T$, where
\begin{equation}\label{eq:H}
 H=\frac{10\ell}{d}\sum_{i\in B}P_{u_i},\qquad
 T=\frac hd G,\qquad
 E=\big(\operatorname{span}\{P_{u_i}:i\in S\}\big)^\perp.
\end{equation}
The orthogonal complement defining $E$ is taken in $\cH$. Let $G$ be a standard Gaussian vector in $E$. In an orthonormal basis of $E$ its coefficients are independent standard real Gaussians. Let $\Pi_E$ denote orthogonal projection onto $E$. For a unit vector $w\in\R^d$, $G[w]=\ip{G}{\Pi_E P_w}$ is a linear combination of the independent Gaussian coordinates of $G$. The sum of the squared coefficients is the variance, so
\begin{equation}\label{eq:variance}
      \E G[w]^2=\norm{\Pi_E P_w}_{\mathrm F}^2\quad (|w|=1).
\end{equation}
The random variables $G[w]$ for different $w$ need not be independent.
\end{definition}

To use the second perturbation we need a lower bound on the variance left after imposing the constraints.

\begin{lemma}[Variance after projection]\label{lem:free}
Under the list conditions of Lemma~\ref{prop:input}, suppose $|w|=1$ and $|w\cdot\widehat u_i|\le3/4$ for all $i\in S$. Then $\norm{\Pi_E P_w}_{\mathrm F}\ge1/2$.
\end{lemma}

\begin{proof}
Fix a unit vector $w$ satisfying the angular hypothesis. We want $\norm{\Pi_E P_w}_{\mathrm F}^2\ge1/4$. Since $\norm{P_w}_{\mathrm F}^2=1-1/d$, it suffices to show that the projection onto the span of the protected matrices has squared norm at most $3/4-1/d$. We first estimate the inner products with those matrices and then account for their failure to be orthogonal.

Order $t_i=(w\cdot\widehat u_i)^2$ decreasingly and let $J$ index the first $\min(K,|S|)$ terms. Evaluating the matrix in~\eqref{eq:small} on the unit vector $w$ gives $\sum_{i\in J}t_i\le21/20$. If $i\notin J$, then $Kt_i\le\sum_{j\in J}t_j$. For $i\in J$ the angular hypothesis gives $t_i^2\le(9/16)t_i$. Using $(t_i-1/d)^2\le t_i^2+d^{-2}$ in both sums, we obtain for $c=(\ip{P_w}{P_{u_i}})_{i\in S}$
\[
 |c|^2=\sum_{i\in S}(t_i-1/d)^2
 \le \frac9{16}\frac{21}{20}
     + |S|\left(\left(\frac{21}{20K}\right)^2+\frac1{d^2}\right)
 =\frac9{16}\frac{21}{20}+o(1).
\]
The error is $O(d^{-1/5}\ell^4)$ by~\eqref{eq:count}. For $S\ne\varnothing$, write $\Pi_{E^\perp}P_w=\sum_{i\in S}\zeta_iP_{u_i}$. Orthogonality of the residual to each $P_{u_i}$ gives $\Gamma_S\zeta=c$. By~\eqref{eq:centreGram} the eigenvalues of $\Gamma_S$ lie in $[9/10,11/10]$. Thus the squared projection length is $\zeta^\top\Gamma_S\zeta=c^\top\Gamma_S^{-1}c\le(10/9)|c|^2$. Subtracting from $\norm{P_w}_{\mathrm F}^2$ gives
\[
 \norm{\Pi_E P_w}_{\mathrm F}^2
  =1-\frac1d-c^\top\Gamma_S^{-1}c
  \ge 1-\frac{10}{9}\frac9{16}\frac{21}{20}-o(1)
  =\frac{11}{32}-o(1)>\frac14 .
\]
If $S$ is empty, then $E=\cH$ and the squared norm is $1-1/d>1/4$. Thus in either case $\norm{\Pi_E P_w}_{\mathrm F}\ge1/2$.
\end{proof}

We first bound the size of the deterministic perturbation in the entire space of forms.

\begin{observation}[Cost of the deterministic change]\label{blk:Cost}
Write $Q_0=I_d+H+T$ and $Q=Q_0\oplus I_m$. Thus the new squared length of the vector $\xi=(u,z/\sqrt d)\in L_0$ is $Q[\xi]=s+H[u]+T[u]$. Write $\ind_A$ for the indicator of a set or event $A$. Let $a_B\in\R^S$ be the indicator vector of $B$. Expanding~\eqref{eq:H} yields $d^2\norm H_{\mathrm F}^2=100\ell^2a_B^\top\Gamma_S a_B$. Since $\norm{\Gamma_S}_{\op}\le11/10$ and $|a_B|^2=|B|$, the count~\eqref{eq:count} gives
\begin{equation}\label{eq:Hsize}
 d^2\norm H_{\mathrm F}^2
  \le 110\ell^2 |B|\le 110V\ell^{C+2}=o(\tm).
\end{equation}
In particular $\norm H_{\op}=o(\delta)$. Also $\norm{P_w}_{\mathrm F}^2=1-1/d$ for $w\ne0$, so that~\eqref{eq:variance} gives an upper bound of one for the variance in any unit direction.
\end{observation}

A finite set of directions will suffice to control the random perturbation in operator norm.

\begin{lemma}[A finite test for a quadratic form]\label{blk:Net}
For every integer $q\ge1$ there is a set $\mathcal N$ of at most $9^q$ unit vectors in $\R^q$ such that every unit vector lies within distance $1/4$ of some $w\in\mathcal N$. Such a set is called a $1/4$-net. For every real symmetric $q\times q$ matrix $A$ the same set satisfies $\max_{w\in\mathcal N}|A[w]|\ge\norm A_{\op}/2$.
\end{lemma}

\begin{proof}
We need one set of test directions independent of $A$. We first bound the size of a net and then show that the net detects a unit eigenvector of maximal absolute eigenvalue.

Choose a maximal $1/4$-separated subset $\mathcal N$ of the sphere. The open balls of radius $1/8$ about the points of $\mathcal N$ are disjoint and contained in the ball of radius $9/8$ about zero. Volume comparison gives $|\mathcal N|\le9^q$, and maximality makes $\mathcal N$ a $1/4$-net. Choose a unit eigenvector $v$ with $|A[v]|=\norm A_{\op}$ and $w\in\mathcal N$ with $|w-v|\le1/4$. Then
\[
 |A[v]-A[w]|=|(v-w)^\top A(v+w)|
 \le |v-w|\norm A_{\op}|v+w|\le\norm A_{\op}/2.
\]
Hence $|A[w]|\ge\norm A_{\op}/2$.
\end{proof}

Applying this test to $T$ disposes of all rows beyond the outer cutoff.

\begin{lemma}[Long rows remain separated]\label{blk:Long}
With probability $1-o(1)$ the new form is positive definite and all rows of initial squared length greater than $1+\delta$ have new squared length greater than one.
\end{lemma}

\begin{proof}
For a row of squared length $s$, the perturbation changes that length by at most $\norm{H+T}_{\op}s$. Thus $\norm{H+T}_{\op}\le\delta/2$ will protect every row with $s>1+\delta$. Observation~\ref{blk:Cost} already gives $\norm H_{\op}\le\delta/4$ for large $d$. It remains to prove $\Prob\{\norm T_{\op}>\delta/4\}=o(1)$.

If $\norm T_{\op}>\delta/4$, Lemma~\ref{blk:Net} with $q=d$ gives a net point $w$ with $|T[w]|>\delta/8$. By~\eqref{eq:variance}, $T[w]$ is centred Gaussian with variance at most $(h/d)^2$. For any centred Gaussian $X$ of variance at most $\sigma^2$, where $\sigma>0$, Markov's inequality for $\e^{tX}$ gives $\Prob(X\ge u)\le\e^{-tu+t^2\sigma^2/2}$. Set $t=u/\sigma^2$ for $u>0$. Applying the resulting bound to $T[w]$ and $-T[w]$ with $u=\delta/8$ and $\sigma=h/d$, then summing over the net, gives
\[
 \Prob\{\norm T_{\op}>\delta/4\}
 \le 2\cdot9^d\exp\left(-\frac{d^2\delta^2}{128h^2}\right)=o(1).
\]
The negative exponent dominates $d\log9$ because $d\delta^2/h^2\to\infty$. Since $\norm H_{\op}\le\delta/4$ for large $d$, the triangle inequality gives probability $1-o(1)$ to the event
$\cA=\{\norm{H+T}_{\op}\le\delta/2\}$. On $\cA$ the form $Q$ is positive definite, and the squared length of a row with $s>1+\delta$ is at least $(1-\delta/2)s>1$. The remaining nonzero rows occur in $\cU$ up to sign.
\end{proof}

Inside the cutoff we use the contribution of each short row to its own length.

\begin{lemma}[Separation survives both changes]\label{blk:A}
With probability $1-o(1)$ the event $\cA$ holds and $Q[\xi]>1$ for every nonzero $\xi\in L_0$.
\end{lemma}

\begin{proof}
We must exclude every nonzero row of new squared length at most one. On $\cA$, Lemma~\ref{blk:Long} excludes all rows with $s>1+\delta$, and part~\ref{item:size} of Lemma~\ref{prop:input} excludes nonzero purely vertical rows below that cutoff. Since opposite rows have equal length, only the representatives in $\cU$ remain.

For $y\in\cU_j$, formula~\eqref{eq:H} gives
\begin{equation}\label{eq:self}
 H[u_y]=\frac{10\ell}{d}|u_y|^2
 \left(\ind_{\{y\in B\}}\left(1-\frac1d\right)+Y_y\right).
\end{equation}
Since $|u_y|^2\le1+\delta\le2$, inequality~\eqref{eq:crossbound} bounds the absolute contribution of $Y_y$ by $20(1+j)/(d\ell)$. We must show $s_y+H[u_y]+T[u_y]>1$. For every $y\in S$, the relation $G\in E$ implies $T[u_y]=(h/d)|u_y|^2\ip{G}{P_{u_y}}=0$.

\emph{Active rows $y\in B$.} Here $j\le1$. By~\eqref{eq:thin}, both $s_y$ and $|u_y|^2$ are at least $1-8\ell/d$. Consequently
\[
 s_y+H[u_y]-1\ge
 \frac{\ell}{d}\left(-8+10(1-8\ell/d)(1-1/d)-40/\ell^2\right)>0
\]
for large $d$, since the bracket tends to two.

\emph{Protected rows $y\in S\setminus B$.} Here $j\ge1$ and $s_y-1\ge j/d$. There is no diagonal term. Hence $s_y+H[u_y]-1\ge (j/d)(1-40/\ell)>0$.

\emph{Unprotected rows $y\in\cU\setminus S$.} Now $j>\ell/2-1\ge\ell/3$. The same error bound gives $|H[u_y]|\le j/(2d)$ for sufficiently large $d$. Failure requires $T[u_y]\le-j/(2d)$. By~\eqref{eq:variance}, the standard deviation of $T[u_y]$ is at most $|u_y|^2h/d\le2h/d$. Apply the one-sided Gaussian bound from Lemma~\ref{blk:Long} with $u=j/(2d)$ and $\sigma=2h/d$. Summing over the rows in~\eqref{eq:count} gives
\[
 \Prob\{\cA,\ \exists \xi\in L_0\setminus\{0\}:Q[\xi]\le1\}
 \le\sum_{j\ge\ell/3}\exp\left(3\ell+j+1-\frac{j^2}{32h^2}\right)=o(1).
\]
For $j\ge\ell/3$, we have $3\ell\le9j$ and $j/(32h^2)\ge\ell^{1/3}/96$. For large $d$ each summand is at most $\e^{-j}$. The geometric tail tends to zero, and Lemma~\ref{blk:Long} gives $\Prob(\cA^c)=o(1)$.
\end{proof}

Covering requires a simultaneous estimate on many correlated evaluations of $G$.

\begin{lemma}[Gaussian concentration]\label{blk:G}
If $X$ is a standard Gaussian vector and $f$ is $L$-Lipschitz with $L>0$, then for $t>0$
\begin{equation}\label{eq:conc}
 \Prob\{f(X)-\E f(X)\ge t\}\le\exp(-2t^2/(\pi^2L^2)).
\end{equation} The same holds for $-f$.
\end{lemma}

\begin{proof}
It suffices to bound the upper tail, since $-f$ has the same Lipschitz constant. We will prove an exponential moment bound for the centred function by expressing a difference of two function values as an integral of Gaussian directional derivatives.

Let $Y$ be an independent copy of $X$ and put $Z_s=X\cos s+Y\sin s$. Suppose first that $f$ is smooth. Fix $\lambda>0$. Conditional on $Y$, apply Jensen's inequality to the convex function $u\mapsto\e^{\lambda u}$ and the variable $f(Y)-f(X)$. For the second application use
\[
 f(Y)-f(X)=\int_0^{\pi/2}\nabla f(Z_s)\cdot Z'_s\dd s
\]
and the probability measure $2\dd s/\pi$ on $[0,\pi/2]$. The two bounds give
\begin{align*}
 \E\e^{\lambda(f(Y)-\E f(Y))}
 &\le \E\e^{\lambda(f(Y)-f(X))}\\
 &\le \frac2\pi\int_0^{\pi/2}
   \E\exp\left(\frac{\pi\lambda}{2}\nabla f(Z_s)\cdot Z'_s\right)\dd s
 \le\exp(\pi^2\lambda^2L^2/8).
\end{align*}
The rotation $(X,Y)\mapsto(Z_s,Z'_s)$ preserves the standard Gaussian law on the product space. Conditional on $Z_s$, the scalar $\nabla f(Z_s)\cdot Z'_s$ is centred Gaussian of variance $|\nabla f(Z_s)|^2\le L^2$. Evaluating the exponential moment at $\pi\lambda/2$ proves the last bound. Markov's inequality applied to $\exp(\lambda(f(Y)-\E f(Y)))$ at threshold $\e^{\lambda t}$ bounds the probability in~\eqref{eq:conc} by
\[
 \exp(-\lambda t+\pi^2\lambda^2L^2/8).
\]
Substitute $\lambda=4t/(\pi^2L^2)$ to obtain~\eqref{eq:conc}.

For a general $L$-Lipschitz function, convolve $f$ with a smooth probability density supported in a ball of radius $\epsilon$. The convolution $f_\epsilon$ is $L$-Lipschitz and $\sup|f_\epsilon-f|\le L\epsilon$. The event $f(Y)-\E f(Y)\ge t$ implies $f_\epsilon(Y)-\E f_\epsilon(Y)\ge t-2L\epsilon$. Apply the smooth bound for $2L\epsilon<t$ and let $\epsilon$ decrease to zero. Replacing $f$ by $-f$ gives the lower tail.
\end{proof}

To apply concentration we first reduce the continuum of targets to a finite family of displacement problems.

\begin{observation}[Rounding and the displacement congruence]\label{blk:Round}
Every point of $\R^n$ can be translated by an element of $L_0$ and then written as
\begin{equation}\label{eq:rounded}
     (\alpha v+e,y/\sqrt d),\qquad
     v\in\Z^d,\quad |e|\le d^{-2},\quad y\in[0,1]^m.
\end{equation}
For a target $(r,t)\in\R^d\times\R^m$, set $z=\lfloor\sqrt d\,t\rfloor$ coordinatewise. Since some coordinate of $b$ is nonzero modulo $p$, one can solve $b\cdot v_0=a\cdot z$ with $v_0\in\Z^d$. Subtract $(\alpha v_0,z/\sqrt d)\in L_0$. Round each coordinate of $r/\alpha-v_0$ to the nearest integer to obtain $v$. With $y=\sqrt d\,t-z$ and $e=r-\alpha(v_0+v)$ we obtain~\eqref{eq:rounded}, since $y\in[0,1)^m$ and $|e|\le\alpha\sqrt d/2\le d^{-2}$. The residue associated to this target is $x=-b\cdot v\in\F_p$. Given $w\in\Z^d$ and $q\in\Z^m$ such that
\begin{equation}\label{eq:displacement}
                    b\cdot w=x+a\cdot q ,
\end{equation}
we have $b\cdot(v+w)=a\cdot q$. Thus $(\alpha(v+w),q/\sqrt d)$ belongs to $L_0$. We call its squared distance from the target in~\eqref{eq:rounded} the \emph{cost} of $(w,q)$. Subtracting the two points gives
\begin{equation}\label{eq:cost}
                 Q_0[u-e]+\frac{|q-y|^2}{d},\qquad u=\alpha w .
\end{equation}
We want a choice of $(w,q)$ making~\eqref{eq:cost} at most $1-h/d$ simultaneously for all $e,y$ in~\eqref{eq:rounded}.
\end{observation}

The congruence lets us add or subtract a protected row when a candidate is nearly parallel to it.

\begin{lemma}[Short displacements or angular separation]\label{blk:R}
Let $x\in\F_p$ be eligible in the sense of Definition~\ref{blk:Trans}. Either a single displacement gives cost at most $1-h/d$ on $\cA$ for all $e,y$ in~\eqref{eq:rounded}, or a binary choice $\beta$ gives a good residue $x+a\cdot\beta$ for which every candidate $u=\alpha w$, $w\in\cT_{x+a\cdot\beta}$, satisfies $|u|>4/5$ and $|\widehat u\cdot\widehat u_i|\le3/4$ for every $i\in S$.
\end{lemma}

\begin{proof}
Fix a residue $x$ for which a binary choice gives a good translate. We first look for a displacement whose horizontal length alone leaves a fixed margin. If no such displacement exists, we will use the congruence to bound the angle of every candidate away from the protected directions.

If we can solve~\eqref{eq:displacement} with $|u|\le4/5$ and $|q|\le10\sqrt\ell$, then on $\cA$ the cost is at most
\[
        (1+\delta/2)(4/5+d^{-2})^2+
                 (10\sqrt\ell+\sqrt m)^2/d<1-h/d.
\]
This includes the possibility $w=0$. Henceforth suppose there is no such solution. Choose $\beta\in\{0,1\}^m$ with $x+a\cdot\beta$ good, and use all candidates $u=\alpha w$ for $w\in\cT_{x+a\cdot\beta}$ with $q=\beta$.

Here the congruence does more than supply many candidates. For each candidate $u$ and each $i\in S$ we have
\begin{equation}\label{eq:angle}
          |u|>4/5,\qquad |u-u_i|>4/5,\qquad |u+u_i|>4/5 .
\end{equation}
In fact, for the last two displacements we may use the labels $\beta-z_i$ and $\beta+z_i$, respectively. They satisfy~\eqref{eq:displacement} with the corresponding integer vectors, and both have length at most $\sqrt m+\sqrt{40\ell}\le10\sqrt\ell$. Thus any exception to~\eqref{eq:angle} would put us back in the preceding case.

Writing $r=|u|$, and using~\eqref{eq:thin}, we find
\[
 |\widehat u\cdot\widehat u_i|\le
 \frac{r^2+|u_i|^2-16/25}{2r|u_i|}
 =\frac{r^2+9/25}{2r}+o(1)\le\frac{17}{25}+o(1)<\frac34 .
\]
Here $4/5<r<\rho=1+o(1)$ and the penultimate expression is increasing in $r$ on this interval. Lemma~\ref{lem:free} now applies to every candidate.
\end{proof}

In the angularly separated case, many candidates retain enough variance even after the deterministic change.

\begin{lemma}[A negative Gaussian evaluation]\label{blk:Hit}
In the second case of Lemma~\ref{blk:R}, after omitting candidates with $|H[\widehat u]|>1/d$, the probability that no remaining candidate satisfies $G[\widehat u]<-4$ is at most $\exp(-c\tm)$.
\end{lemma}

\begin{proof}
The goal is to find a retained candidate with $G[\widehat u]<-4$, except on an event of probability at most $\exp(-c\tm)$. The evaluations share the same random matrix. We therefore count successful candidates with a Lipschitz function, so that a single concentration estimate controls the event of no successes.

Let $D$ count the candidates with $|H[\widehat u]|>1/d$. Apply~\eqref{eq:bessel} to $H$ and the entire translated list. By~\eqref{eq:good} the Gram operator norm is at most $11/10$, so
\[
 D/d^2\le\sum_u H[\widehat u]^2\le(11/10)\norm H_{\mathrm F}^2.
\]
Thus $D=o(\tm)$ by~\eqref{eq:Hsize}. The number $N'$ of remaining candidates satisfies $N'\ge\tm/2-D\ge\tm/3$. On the remaining list define
\[
        F(G)=\sum_{u}\psi(G[\widehat u]),\qquad
        \psi(s)=\min\{1,\max(0,-4-s)\}.
\]
For each remaining candidate, $G[\widehat u]$ has the law of $\sigma_u Z$ with $Z$ standard normal and $\sigma_u\ge1/2$ by~\eqref{eq:variance} and Lemma~\ref{lem:free}. If $Z\le-10$, then $\sigma_u Z\le-5$ and $\psi(\sigma_u Z)=1$. Thus $\E F\ge c_0N'$ for $c_0=\Prob(Z\le-10)>0$. Since $\psi$ is $1$-Lipschitz, the triangle inequality and Cauchy--Schwarz applied to the absolute differences and the vector of ones give
\begin{align*}
 |F(G)-F(G')|
 &\le\sqrt{N'}\left(\sum_u((G-G')[\widehat u])^2\right)^{1/2}\\
 &\le\sqrt{2N'}\norm{G-G'}_{\mathrm F},
\end{align*}
where the second bound applies~\eqref{eq:bessel} to $G-G'$ on the full list. The nonnegative sum $F$ vanishes exactly when all retained evaluations are at least $-4$. Apply~\eqref{eq:conc} to $-F$ on $E$ with $L=\sqrt{2N'}$ and $t=c_0N'$. Since $F=0$ implies $\E F-F\ge t$, we obtain
\begin{equation}\label{eq:miss}
                   \Prob\{F(G)=0\}\le \e^{-cN'}\le \e^{-c'\tm}.
\end{equation}
Since $F(G)>0$ exactly when a retained evaluation is below $-4$, the estimate bounds the probability of missing every retained candidate.
\end{proof}

The shortening must exceed the combined costs of vertical displacement and rounding.

\begin{lemma}[Shortening one candidate]\label{blk:H}
On $\cA$, any candidate of Lemma~\ref{blk:Hit} satisfying $|H[\widehat u]|\le1/d$ with $G[\widehat u]<-4$ has cost at most $1-h/d$ for all allowed rounding errors and heights.
\end{lemma}

\begin{proof}
Fix a retained candidate with $G[\widehat u]<-4$. We must bound~\eqref{eq:cost} uniformly for $|e|\le d^{-2}$ and $y\in[0,1]^m$. Since $q=\beta$ is binary, $|q-y|^2\le m$. Before rounding, the horizontal contribution is at most $|u|^2(1+1/d-4h/d)$ by the bounds on $H$ and $G$.

On $\cA$ the rounding error increases the squared horizontal cost by at most $(1+\delta/2)(2\rho d^{-2}+d^{-4})\le 1/d$. As $16/25<|u|^2<1+h/d$, the total cost in~\eqref{eq:cost} is at most
\[
 |u|^2(1+1/d-4h/d)+(m+1)/d
 \le 1+\frac{h+m+3-4h\cdot16/25}{d}
 \le 1-h/d
\]
by~\eqref{eq:compare}. The choice works for the entire range of $e$ and $y$.
\end{proof}

Averaging over residues avoids a union bound that would depend on the size of the prime.

\begin{lemma}[One form for almost all residues]\label{blk:Avg}
There is a choice of $G$ on $\cA$ such that $Q[\xi]>1$ for all nonzero $\xi\in L_0$ and, for all but fewer than $2p\,d^{-4d}$ residues $x$, some solution of~\eqref{eq:displacement} has cost at most $1-h/d$ uniformly in the allowed $e,y$.
\end{lemma}

\begin{proof}
Call a residue covered if some solution of~\eqref{eq:displacement} has cost at most $1-h/d$ for every allowed $e,y$ in~\eqref{eq:rounded}. We need a single $G$ for which separation holds and fewer than $2pt$ residues are missed, where $t=d^{-4d}$. Part~\ref{item:cover} of Lemma~\ref{prop:input} already allows up to $pt$ exceptional residues. We can therefore afford fewer than $pt$ further failures among the eligible residues.

For each eligible $x$, fix the choices of Lemma~\ref{blk:R} before drawing $G$. In the short-displacement case every $G$ on $\cA$ covers $x$. In the angularly separated case let $F_x$ denote the sum in Lemma~\ref{blk:Hit}. On $\cA$, the inequality $F_x(G)>0$ gives a candidate with $G[\widehat u]<-4$, and Lemma~\ref{blk:H} then covers $x$.

Let $\fail_G$ consist of the eligible residues in the second case with $F_x(G)=0$. We estimate the expected \emph{proportion} of failures, because $p$ has no upper bound. Summing~\eqref{eq:miss} over at most $p$ residues gives
\[
 \E\frac{|\fail_G|}{p}\le \e^{-c'\tm}=o(t).
\]
Indeed, $\log(1/t)=4d\log d=o(\tm)$. Markov's inequality now gives $\Prob\{|\fail_G|\ge pt\}\le\E|\fail_G|/(pt)=o(1)$. This estimate uses the original Gaussian law, without conditioning on $\cA$.

By Lemma~\ref{blk:A}, the probability that $\cA$ and separation both hold tends to one. The union bound therefore gives a choice of $G$ satisfying both conditions and $|\fail_G|<pt$. Adding the at most $pt$ exceptional residues proves the claimed bound.
\end{proof}

The uniform margin in the covering radius lets us use a nearby successful displacement for each missed residue.

\begin{lemma}[From residues to all points]\label{blk:F}
Under the assumptions of Lemma~\ref{prop:input}, the lattice $Q^{1/2}L_0$ for the choice in Lemma~\ref{blk:Avg} satisfies~\eqref{eq:gap}.
\end{lemma}

\begin{proof}
Fix the form supplied by Lemma~\ref{blk:Avg} and set $t=d^{-4d}$. Separation is already established. To obtain the covering bound, we must handle the fewer than $2pt$ missed residues. We show that every target has more than $2pt$ distinct residues within a displacement of $Q$-length at most $2d^{-2}$. The margin $h/d$ in squared distance will absorb this displacement.

For any $x\in\F_p$, consider its neighbours
\[
 \{x+b\cdot w:w\in\Z^d,\ |\alpha w|\le d^{-2}\}.
\]
Distinct $w$ in this ball give distinct residues. Otherwise their difference gives a nonzero lattice row of label zero and length at most $2d^{-2}$, contradicting~\eqref{eq:thin}. Since $\sqrt d\,d^{-3}\le d^{-2}$, the cube $\{0,\ldots,J\}^d$ with $J=\lfloor1/(\alpha d^3)\rfloor$ supplies at least $(J+1)^d$ neighbours. Their proportion is at least
\[
          \frac{(J+1)^d}{p}>\frac{V}{\kappa_d d^{3d}}>2t ,
\]
where we used $\kappa_d\le2^d$. Thus some neighbour $x'=x+b\cdot w$ is already covered.

Replace $v$ in~\eqref{eq:rounded} by $v-w$. The new residue is $x'$ and the error $e$ is unchanged. Returning to the original target costs at most $2d^{-2}$ in $Q$-distance. Here $\norm{Q_0}_{\op}\le4$ on $\cA$, and $1-\sqrt{1-h/d}\ge h/(2d)>2d^{-2}$ for large $d$. By separation, the image $\Lambda=Q^{1/2}L_0$ is therefore a lattice satisfying
\[
           R(\Lambda)\le\sqrt{1-h/d}+2d^{-2}<1<\lambda_1(\Lambda).
\]
This proves Theorem~\ref{thm:main} subject to Lemma~\ref{prop:input}.
\end{proof}

\section{Comparison with Poisson sampling}\label{sec:comparison}

Section~\ref{sec:geometry} reduces the theorem to finding a single congruence satisfying Lemma~\ref{prop:input}. For a random congruence, linearly independent rows are selected independently, but a rational relation can force further selections. Our objective is Lemma~\ref{lem:compare}, which compares expectations of sums over distinct selected rows with the corresponding Poisson integrals. The comparison must work for signed products, since cancellation in the Gram matrix estimates is essential.

\begin{definition}[Sampling and order of limits]\label{blk:Limits}
Choose $b\in\F_p^d$ and $a\in\F_p^m$ independently and uniformly, including the possibility $b=0$. In estimating the proportion of good residues we also take $x$ uniform in $\F_p$, independently of $b$. A limit in $p$ is always through primes, with $n$ fixed. We will write $o(1)$ for an error whose upper limit in absolute value as $p\to\infty$ tends to zero as $n\to\infty$. The constants $c,C>0$ may change from one occurrence to the next.
\end{definition}

The comparison rests on a distinction between independent rows and rows satisfying a rational relation.

\begin{remark}[Stopping at one dependence]\label{blk:Rogers}
The following argument has the same division into independent rows and rational relations as Rogers' mean value formula~\cite{RogersMean}. Here the probability space is finite. There is a useful way of avoiding the enumeration of systems of relations. We stop at the first dependence, and pay for it even when the test we were interested in had either sign.
\end{remark}

The relevant notion of independence includes the vertical labels.

\begin{definition}[Ordinary and exceptional rows]\label{blk:Rows}
Before imposing the congruence, we have a deterministic set of possible rows. We make the following conventions.
\begin{enumerate}
\item For $\cT_x$ take all $v\in\Z^d$ with $0<|\alpha v|<\rho$. The row is $(v,1)$ and the selecting vector is $(b,-x)$. All rows are called ordinary.
\item For $\cU$ take all $(v,z)\in\Z^d\times\Z^m$ with first nonzero coordinate of $v$ negative and $s(v,z)\le1+\delta$. The row is $(v,z)$ and the selecting vector is $(b,-a)$. The ordinary rows are the ones satisfying the length condition for $S$. The other rows are called exceptional.
\end{enumerate}
In each case selection means that the scalar product is zero modulo $p$. We call a tuple of rows \emph{independent} when the full rows, including their labels, are linearly independent over $\mathbb Q$. The selecting vector is uniform in $\F_p^{d+1}$ for the translated experiment and in $\F_p^{d+m}$ for the centred experiment.
\end{definition}

The mesh normalisation determines a continuous intensity for each label.

\begin{definition}[The continuous reference experiment]\label{blk:Pois}
Give the corresponding continuous regions the measure
\[
                 \eta(\dd u,\{z\})=\frac V{\kappa_d}\dd u
\]
for each allowed label. In the translated experiment there is a single label and $0<|u|<\rho$. In the centred experiment $u\ne0$ is lexicographically smaller than $-u$, and $|u|^2+|z|^2/d\le1+\delta$. Up to a null set this is the negative half of each ball. Write $\ep$ for expectation for a Poisson process of intensity $\eta$. Equivalently its size has a Poisson distribution of mean the total mass, and given its size its points are independent samples from the normalised measure.
\end{definition}

The natural quantities to compare are sums over distinct points.

\begin{lemma}[Poisson factorial sums]\label{blk:U}
Let $f$ be a bounded measurable function of $r$ points, including their labels. In either model put
\[
     F_f=\sum_{y_1,\ldots,y_r}^{\ne} f(y_1,\ldots,y_r),
\]
where the sum runs over ordered tuples of distinct points, and integer rows are evaluated at their scaled horizontal coordinates. We have
\begin{equation}\label{eq:factorial}
                    \ep F_f=\int f\dd\eta^{\otimes r}.
\end{equation}
\end{lemma}

\begin{proof}
We compute the expectation of the ordered sum by conditioning on the number of Poisson points. The count of ordered choices will cancel the normalisation of the sampling measure.

For $r=0$ both sides equal the value of $f$ on the empty tuple. Suppose $r\ge1$ and write $\mu$ for the total mass of $\eta$. If $\mu=0$, both sides vanish. Otherwise, conditional on $N=n$, the $n$ points are independent with law $\eta/\mu$. There are $(n)_r=n!/(n-r)!$ ordered choices for $n\ge r$ and none for $n<r$. Each choice contributes $\mu^{-r}\int f\dd\eta^{\otimes r}$ in expectation. Averaging the count gives
\[
 \E(N)_r=\e^{-\mu}\sum_{n=r}^\infty\frac{\mu^n}{(n-r)!}=\mu^r,
\]
which cancels the normalising factor $\mu^{-r}$.
\end{proof}

We can compare several such sums at once by excluding the same dependent configurations.

\begin{definition}[Common independence event]\label{blk:Good}
Let $\cG$ be the event that every set of at most $K$ distinct selected rows containing at most one exceptional row is independent. The event refers to the experiment at hand.
\end{definition}

On this event even signed tests admit a uniform error estimate.

\begin{lemma}[Signed comparison of tuple sums]\label{lem:compare}
In either experiment let $r$ be an integer with $0\le r\le K$. Let $f$ be a real-valued measurable function of $r$ labelled points as in Lemma~\ref{blk:U}. Assume $|f|\le1$ and suppose $f$ vanishes on tuples containing more than one exceptional row. For each fixed choice of labels suppose that $f$ is almost everywhere continuous in the horizontal variables and does not depend on $p$. For some absolute $c>0$ and all sufficiently large $n$,
\begin{equation}\label{eq:compareP}
        \limsup_{p\to\infty}\left|
           \E[\ind_{\cG}F_f]-\ep F_f\right|\le \e^{-cd}.
\end{equation}
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:comparison}, page~\pageref{proof:compare}.}
\end{lemma}

The size of the error allows us to combine many tests before choosing the prime.

\begin{observation}[Total error]\label{blk:Sum}
Taking $r=0$ and $f=1$ in Lemma~\ref{lem:compare} gives
\[
 \limsup_p\Prob(\cG^c)\le\e^{-cd}.
\] We use the same event for all the tests in a given experiment. The estimate can be summed with coefficients whose absolute values total $\exp(o(d))$, at the cost of decreasing $c$. The number of terms is finite at each fixed $d$. No uniform rate of Riemann sum convergence in $d$ is asserted.
\end{observation}

We begin the proof of Lemma~\ref{lem:compare} by computing the contribution of the independent tuples.

\begin{lemma}[Selection and the independent contribution]\label{blk:Ind}
In either experiment, an independent $j$-tuple with $j\le2K$ is selected with probability $p^{-j}$ for sufficiently large $p$. For the tests in Lemma~\ref{lem:compare}, the unrestricted independent contribution converges to the Poisson mean.
\end{lemma}

\begin{proof}
Fix either experiment. We need the selection probability of each independent tuple and the limit of the resulting weighted sum. The first step requires that reduction modulo $p$ preserve the row rank, uniformly over the allowed tuples.

Put $H_0=\lceil 2/\alpha+2\sqrt d\rceil$. The entries of every row are at most $H_0$ in absolute value, and $H_0=O_d(p^{1/d})$. For $1\le j\le 2K<d$ we have $j!H_0^j<p$ once $p$ is sufficiently large. A nonzero minor of order $j$ is then still nonzero modulo $p$. It follows that any $j$ independent rows are selected together with probability exactly $p^{-j}$, since the map obtained by evaluating these rows on the selecting vector is onto $\F_p^j$.

First sum over independent tuples without imposing $\cG$. Since $p^{-1}=(V/\kappa_d)\alpha^d$, the expected sum tends to the right hand side of~\eqref{eq:factorial} by Riemann integration. To make the independence restriction precise, fix the labels. The rational rank of the integer rows equals their real rank, and scaling the first $d$ columns by $\alpha$ preserves it. Thus we can use a fixed integrand which is zero on rank defects. The rank-deficient tuples lie in a proper algebraic set, since almost every $r$-tuple of horizontal vectors is independent for $r\le d$. Repeated rows are already excluded. The spherical and sign boundaries have measure zero and there are only finitely many labels.
\end{proof}

To impose the common event we must also control independent tuples that occur in a bad sample.

\begin{lemma}[Stopping at the first relation]\label{blk:First}
The loss on restricting the independent sum to $\cG$ is bounded by the expected number of lists of length at most $2K$ ending in their first dependence, with at most two exceptional rows.
\end{lemma}

\begin{proof}
Fix a test $f$ of arity $r$ as in Lemma~\ref{lem:compare}. We need to bound the absolute contribution of independent tuples discarded on $\cG^c$. Since $|f|\le1$, each such tuple with nonzero weight costs at most one. We will inject these tuples into the lists counted in the statement.

Fix a sample in $\cG^c$ and choose a dependent set $D$ of at most $K$ selected rows containing at most one exceptional row. Start with an ordered independent tuple of nonzero weight. Append the rows of $D$ missing from the tuple in a fixed order, stopping at the first dependence. The procedure must stop because the full union contains $D$. The resulting list has length at most $r+|D|\le2K$. Only the original tuple and $D$ can each contribute one exceptional row.

The first $r$ entries recover the original tuple, so distinct initial tuples produce distinct stopped lists. For $r=0$ the only initial tuple is empty and the same procedure produces a witness. Taking expectations of the samplewise count proves the absolute error bound.
\end{proof}

A list stopped in this way has a single relation, so one row determines the cost of the dependence.

\begin{definition}[A primitive relation of maximal coefficient]\label{blk:Pivot}
Consider a list counted in Lemma~\ref{blk:First}. There is a unique primitive integer relation up to sign. Let $t$ be the largest absolute coefficient. Omit a row at which this maximum occurs, resolving ties by position, and write the relation as
\[
                   t y_*=\sum_{i=1}^j c_i y_i,\qquad
             |c_i|\le t,\quad \gcd(t,c_1,\ldots,c_j)=1.
\]
The remaining rows are independent, as the coefficient of $y_*$ in the unique relation is nonzero. They determine $y_*$. We use $p^{-j}$ as an upper bound on the probability of selection, without dividing by $t$ in $\F_p$.
\end{definition}

At a fixed coefficient height, divisibility supplies a saving in each horizontal coordinate.

\begin{lemma}[Counting at fixed height]\label{blk:Fixed}
For fixed labels and coefficients the remaining independent rows contribute at most $t^{-d}\prod_i VR_i^d$ in the limit, where $R_i$ bounds the horizontal radius of row $i$.
\end{lemma}

\begin{proof}
Fix the labels and a primitive relation $t y_*=\sum_{i=1}^j c_i y_i$ as in Definition~\ref{blk:Pivot}. The independent rows determine $y_*$ uniquely. We seek an upper bound, so we retain only the integrality of the omitted horizontal row. Each of its $d$ coordinates imposes one congruence modulo $t$.

Every column of the remaining array belongs to
\[
    M=\left\{w\in\Z^j:\sum_i c_iw_i=0\bmod t\right\}.
\]
Primitivity implies that $M$ has index $t$ in $\Z^j$. Fix the coefficients and the labels. Allow the horizontal variables to run in balls of radii $R_i$, where we can take
\[
           R_{\mathrm{o}}=\sqrt{1+\ell/(2d)}\quad\text{for ordinary rows},
           \qquad R_*=\sqrt{1+\delta}\quad\text{otherwise}.
\]
Here $\rho\le R_{\mathrm{o}}$ for large $d$. At fixed $t$ there are $t^{j-1}$ choices of residues per horizontal column. Within each residue class we have a Riemann sum of mesh $t\alpha$ in $jd$ variables. Discarding the restrictions on the omitted row gives the limiting upper bound
\begin{equation}\label{eq:fixed}
    t^{(j-1)d}t^{-jd}\prod_{i=1}^j VR_i^d
            =t^{-d}\prod_{i=1}^j VR_i^d .
\end{equation}
\end{proof}

When the height is one there is no divisibility saving, so we retain the ball constraint on the omitted row.

\begin{lemma}[Saving at height one]\label{blk:Unit}
At height one the joint contribution of the two chosen variables is at most $2(9/10)^d(VR_*^d)^2$, even if either row is exceptional.
\end{lemma}

\begin{proof}
At height $t=1$ the factor $t^{-d}$ in~\eqref{eq:fixed} gives no saving. To recover an exponentially small factor we use the omitted constraint $|u_*|\le R_*$, keeping two of the independent horizontal variables free. At least two coefficients $c_i$ are nonzero. Otherwise we obtain a zero row or two equal or opposite rows. The orientation excludes opposites in the centred list, and the final coordinate $1$ excludes them in the translated list.

The boundary of the extra ball condition has measure zero, since the map from the remaining horizontal variables to the omitted one is linear and onto $\R^d$. Thus we can retain this condition when taking the Riemann sum limit. Fix all but two of the variables with coefficients $\pm1$ and absorb the signs into those variables. We have
\[
                  |u|,\ |v|,\ |u+v-w|\le R_*
\]
for some fixed $w$. The identity
\[
 |u-w|^2+4|v-(w-u)/2|^2=2|v|^2+2|u+v-w|^2
\]
implies that either $|u-w|\le9R_*/10$ or $|v-(w-u)/2|\le9R_*/10$. Indeed $5(9/10)^2>4$. In the first case the variable $u$ lies in a ball of radius $9R_*/10$ around $w$, and $v$ lies in the original ball of radius $R_*$. In the second case fix $u$ in its original ball and integrate $v$ over the ball of radius $9R_*/10$ about $(w-u)/2$. Each case contributes at most $(9/10)^d$ times the product of the volumes of two balls of radius $R_*$. The two corresponding factors in~\eqref{eq:fixed} can thus be replaced by
\begin{equation}\label{eq:two}
                      2(9/10)^d(VR_*^d)^2 .
\end{equation}
\end{proof}

Passing from fixed heights to all heights requires a majorant independent of the mesh.

\begin{lemma}[Uniform summability in the height]\label{blk:Tail}
For fixed $d$ and fixed primitive coefficients of height $t$, the contribution for fixed labels is $O_d(t^{-d})$ uniformly for large $p$.
\end{lemma}

\begin{proof}
To sum the bounds over primitive relations, we need a bound independent of $p$ even when $t$ grows with $p$. The desired factor $t^{-d}$ will come from bounding the number of possible columns separately in each of the $d$ horizontal coordinates.

Suppose the summand is nonempty. Recall that $M$ is the index-$t$ lattice defined by $\sum_i c_i w_i\equiv0\bmod t$, and $H_0=\lceil2/\alpha+2\sqrt d\rceil$ bounds every entry. Independence of the full rows supplies $j$ linearly independent columns in $M\cap[-H_0,H_0]^j$. It is important here to include the label columns. Each coset of $M$ has a representative in $[-jH_0,jH_0]^j$. Indeed, expand any integer vector in this real basis and subtract the integer parts of its coefficients times the corresponding columns. The $t$ translates of $M\cap[-H_0,H_0]^j$ by these representatives are disjoint. Consequently
\[
       |M\cap[-H_0,H_0]^j|\le \frac{(2(j+1)H_0+1)^j}{t}.
\]
Raise this bound to the power $d$ for the horizontal columns and multiply by $p^{-j}$. We obtain $O_d(t^{-d})$, uniformly in $p$. Even after allowing $(2t+1)^{2K}$ choices of coefficients the majorant is summable. We may truncate at fixed height, take the upper limit in $p$, and then remove the truncation.
\end{proof}

\begin{lemma}[Total cost of primitive relations]\label{blk:Q}
The upper limit of the expected number of lists in Lemma~\ref{blk:First} is exponentially small in $d$.
\end{lemma}

\begin{proof}
We must show that the expected number of stopped lists is at most $\e^{-cd}$ in the upper limit in $p$. The saving comes from Lemma~\ref{blk:Unit} for $t=1$ and Lemma~\ref{blk:Fixed} for $t\ge2$. Lemma~\ref{blk:Tail} justifies summation over all heights at fixed $d$. We now bound the number of choices that multiply these savings.

There are at most $(1+2\sqrt{2d})^m$ labels per row. Even over $2K$ rows the total factor is $\exp(o(d))$ since $Km\ell=o(d)$. The choices of $j$, of positions, and even of an ordering cost at most $\exp(O(K\log K))=\exp(o(d))$. Finally
\[
       V(R_{\mathrm{o}})^d\le d^{7/4},\qquad VR_*^d\le V\exp(d/(2\ell^3)).
\]
At most four factors require the larger radius, counting the two enlarged in~\eqref{eq:two}. Thus the upper limit of the expected number of lists is at most
\[
 \exp(o(d))\left(2(9/10)^d\,3^{2K}
             +\sum_{t\ge2}(2t+1)^{2K}t^{-d}\right)
      \le \e^{-cd}.
\]
For the last inequality use $2t+1\le t^3$ for $t\ge2$ and bound the sum of $t^{6K-d}$ by its first term and an integral.
\end{proof}

The independent contribution and the cost of discarding bad samples now give the signed comparison.

\begin{proof}[Proof of Lemma~\ref{lem:compare}]\phantomsection\label{proof:compare}
Fix either experiment and a test $f$ of arity $r\le K$ satisfying the hypotheses of Lemma~\ref{lem:compare}. Let $I_f$ be the sum over independent ordered tuples, without imposing $\cG$. Every nonzero term of $F_f$ uses at most one exceptional row. Hence on $\cG$ every such tuple is independent, and
\[
 \left|\E[\ind_{\cG}F_f]-\ep F_f\right|
 \le \left|\E I_f-\ep F_f\right|+
       \E[\ind_{\cG^c}|I_f|].
\]
At fixed $d$ the first term tends to zero by Lemma~\ref{blk:Ind}. The injection in Lemma~\ref{blk:First} bounds the second term by the expected number of stopped lists, whose upper limit is at most $\e^{-cd}$ by Lemma~\ref{blk:Q}. This proves~\eqref{eq:compareP} for signed tests, including $r=0$.
\end{proof}

The error estimate explains why the distinction between ordinary and exceptional rows was necessary.

\begin{remark}[Why the larger radius is exceptional]\label{blk:Loss}
If we used the larger radius throughout, the factor $(1+\delta)^{dK/2}$ would cost $\exp(\Theta(d^2/\ell^5))$. Even the saving in~\eqref{eq:two} would be of no use. In the application the only exceptional row will be the one whose length we wish to estimate.
\end{remark}

\section{Random directions and their Gram matrix}\label{sec:gram}

The Poisson integrals in Section~\ref{sec:comparison} involve independent directions. The Gram matrix entries still share directions. Our first task is to bound a trace moment of order forty for the centred list. The translated lists require a smaller failure probability. For those lists we use the fixed moment to locate the mean of a function of the directions, then use concentration to control moments whose order grows with $d$.

\begin{observation}[Removing the orientation]\label{blk:Dir}
A \emph{uniform direction} has the rotation-invariant probability distribution on the unit sphere in $\R^d$. Conditional on the count, the translated Poisson sample consists of independent uniform points in a ball. Polar coordinates give independent uniform directions.

For the centred sample, fix a label of positive mass. The horizontal region is a half-ball up to a set of measure zero. If $\theta$ is a uniform direction, choosing the sign of $\theta$ so that the first nonzero coordinate is negative gives the direction law in this half-ball. Since $P_{-\theta}=P_\theta$, the resulting matrix has the same law as $P_\theta$. This law is independent of the label. Thus for either sample, conditional on a count $N$, the matrices have the joint law of $P_{\theta_1},\ldots,P_{\theta_N}$ for independent uniform directions $\theta_i$. We write $\Gamma$ for their Gram matrix in~\eqref{eq:gram}.

For a real random variable $X$ and $r\ge1$ write $\norm X_{L^r}=(\E|X|^r)^{1/r}$.
\end{observation}

Two moment identities quantify the size and covariance of the centred projectors.

\begin{lemma}[Spherical moments and isotropy]\label{blk:I}
Let $\theta$ be a uniform direction, $w\in\R^d$ a unit vector and $D,F\in\cH$. For every integer $r\ge1$, with $(2r-1)!!=\prod_{j=1}^r(2j-1)$, we have
\begin{align}
 \E (w\cdot\theta)^{2r}&=
 \frac{(2r-1)!!}{d(d+2)\cdots(d+2r-2)}, \label{eq:sphere}\\
 \E\ip{P_\theta}{D}\ip{P_\theta}{F}
              &=\frac{2}{d(d+2)}\ip{D}{F}.\label{eq:isotropy}
\end{align}
\end{lemma}

\begin{proof}
Both identities concern a uniform direction. We compute the corresponding Gaussian moments and divide out the independent radial moment. For the second identity the trace-zero hypothesis removes one of the three fourth-moment terms.

Write a standard Gaussian vector as $g=R\theta$. Polar coordinates show that $R=|g|$ and $\theta$ are independent. For each integer $r\ge1$, differentiation of $\E\e^{t(w\cdot g)}=\e^{t^2/2}$ at zero to order $2r$ gives $(2r-1)!!$. Differentiation of $\E\e^{tR^2}=(1-2t)^{-d/2}$ to order $r$ gives $d(d+2)\cdots(d+2r-2)$. Dividing the moments proves~\eqref{eq:sphere}.

For~\eqref{eq:isotropy}, independence of the Gaussian coordinates and the moments $\E g_i^2=1$, $\E g_i^4=3$ give
\[
 \E(g_i g_j g_k g_l)=
 \delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk},
\]
where $\delta_{ij}$ is the Kronecker delta. Multiply by $D_{ij}F_{kl}$ and sum over all four indices. Symmetry gives $\E D[g]F[g]=\tr D\tr F+2\tr(DF)$. Since $D,F$ have trace zero, $D[g]=R^2\ip{P_\theta}{D}$ and $F[g]=R^2\ip{P_\theta}{F}$. Divide by $\E R^4=d(d+2)$.
\end{proof}

In a cyclic product, isotropy gives an extra factor of order $d^{-2}$ whenever we remove a singleton.

\begin{lemma}[A single cyclic word]\label{blk:Word}
Write $A=\Gamma-I$. Each diagonal entry is $-1/d$ and each off-diagonal entry has $L^{40}$ norm $O(1/d)$ by~\eqref{eq:sphere}. Consider a word $i_1,\ldots,i_s$ of length $1\le s\le40$ on $q$ distinct letters, read cyclically with $i_{s+1}=i_1$. Then
\begin{equation}\label{eq:word}
         \left|\E\prod_{j=1}^s A_{i_j i_{j+1}}\right|
          \ll d^{-\max(s,2q-2)} .
\end{equation}
\end{lemma}

\begin{proof}
Fix a cyclic word of length $s$ on $q$ distinct letters. We need a bound by $d^{-s}$ when $s\ge2q-2$ and by $d^{-2q+2}$ when $s<2q-2$. A moment estimate for one entry suffices in the first range. The second range requires an additional saving from directions that occur only once.

Let $P_i=P_{\theta_i}$, where the $\theta_i$ are independent uniform directions. For $i=j$ the entry $A_{ii}$ equals $-1/d$. For $i\ne j$, condition on $\theta_i$ and apply~\eqref{eq:sphere} with $w=\theta_i$ and $r=40$. The triangle inequality in $L^{40}$ gives
\[
 \norm{A_{ij}}_{L^{40}}
 \le \big(\E|\theta_i\cdot\theta_j|^{80}\big)^{1/40}+1/d
 \le \big((79!!)^{1/40}+1\big)/d.
\]
Thus every entry has $L^s$ norm at most $C/d$ for $1\le s\le40$, since the underlying measure is a probability measure.

\emph{The range $s\ge 2q-2$.}
Set $X_j=A_{i_j i_{j+1}}$ for $1\le j\le s$. When $s\ge2$, H\"older's inequality with $s$ exponents all equal to $s$ gives
\[
 \left|\E\prod_{j=1}^s X_j\right|
 \le \E\prod_{j=1}^s |X_j|
 \le \prod_{j=1}^s\norm{X_j}_{L^s}
 \le C^s d^{-s}.
\]
For $s=1$ the product consists of one diagonal entry. In the stated range $\max(s,2q-2)=s$, so the estimate proves~\eqref{eq:word} without any independence assumption on the factors.

\emph{The range $s<2q-2$.}
We use induction on the number $q$ of distinct letters. The preceding range covers every word with $q=1$ or $q=2$, since $s\ge q$. Fix $q\ge3$ and suppose~\eqref{eq:word} holds for every cyclic word of length between one and forty on fewer than $q$ letters. If every letter occurred at least twice, then $s\ge2q$. Choose a letter $b$ occurring exactly once and denote the preceding and following letters by $a$ and $c$. Both differ from $b$.

Condition on all directions except $\theta_b$. Only $A_{ab}$ and $A_{bc}$ depend on $\theta_b$. Formula~\eqref{eq:isotropy} with $D=P_a$ and $F=P_c$ gives
\[
 \E_{\theta_b}(A_{ab}A_{bc})=\frac{2}{d(d+2)}\ip{P_a}{P_c}.
\]
If $a\ne c$, the inner product equals $A_{ac}$. Deleting $b$ leaves a cyclic word of length $s-1$ on $q-1$ letters. If $a=c$, the inner product equals $1-1/d$. Replace the consecutive segment $a,b,a$ by one occurrence of $a$. The two outside edges keep their original endpoints, and the new word has length $s-2$ on $q-1$ letters. In this case $s\ge q+1$, so the new word has at least two positions.

In either reduction the induction hypothesis bounds the absolute expectation of the new product by $O(d^{-2(q-1)+2})$. Multiplication by $2/(d(d+2))$ and, for $a=c$, by $1-1/d$ gives $O(d^{-2q+2})$. All constants are absolute since $q\le s\le40$.
\end{proof}

Only the number of distinct letters remains to be counted in the trace expansion.

\begin{lemma}[The fortieth trace moment]\label{lem:forty}
Uniformly for $1\le N\le 6d^{9/5}$,
\[
                    \E\tr((\Gamma-I)^{40})\ll d^{-11/5}.
\]
\end{lemma}

\begin{proof}
For $N\le6d^{9/5}$ we need a uniform bound of order $d^{-11/5}$. Each distinct index costs a factor of at most $N$ in the trace expansion. We group words by the number of distinct indices so that the second exponent in~\eqref{eq:word} offsets this cost.

Put $A=\Gamma-I$. Expanding the matrix product gives
\[
 \tr(A^{40})=\sum_{i_1,\ldots,i_{40}=1}^N
 A_{i_1i_2}\cdots A_{i_{39}i_{40}}A_{i_{40}i_1}.
\]
For $q$ distinct letters there are at most $N^q$ ordered choices of letters and $q^{40}$ assignments to the positions. Since $q\le40$, Lemma~\ref{blk:Word} with $s=40$ yields
\[
 \E\tr(A^{40})\ll\sum_{q=1}^{40}N^q d^{-\max(40,2q-2)}.
\]
Substitute $N\le6d^{9/5}$. For $q\le21$ the exponent of $d$ is $9q/5-40$, increasing to $-11/5$. For $q\ge21$ the exponent is $2-q/5$, decreasing from $-11/5$. Summing forty terms preserves the bound.
\end{proof}

For translated lists the fixed moment serves a different purpose.

\begin{remark}[Why the moment order must grow]\label{blk:High}
The fortieth moment controls the centred Gram matrix through Markov's inequality. For the translates we need a failure probability far smaller than any negative power of $d$. Directly extending the word count to long words would require control of constants depending on their length. We use the fixed moment only to locate the mean of a Lipschitz function.
\end{remark}

\begin{lemma}[Growing trace moments]\label{lem:grow}
Put $k=2\lfloor K/2\rfloor$. Uniformly for $1\le N\le6d^{9/5}$,
\[
           10^k\,\E\tr((\Gamma-I)^k)=o(\e^{-K}).
\]
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:gram}, page~\pageref{proof:grow}.}
\end{lemma}

To bound this moment we first locate the singular values on average.

\begin{observation}[Mean singular value distortion]\label{blk:Dist}
For independent standard Gaussian vectors $g_1,\ldots,g_N$ in $\R^d$ set
\[
 f(g)=\sup_{|a|=1}
       \left|\left\|\sum_{i=1}^N a_i P_{g_i}\right\|_{\mathrm F}-1\right|.
\]
For each unit vector $a$, let $s_a=\norm{\sum_i a_iP_{g_i}}_{\mathrm F}$. Then $a^\top(\Gamma-I)a=s_a^2-1$. Since $1\le s_a+1\le2+f$, taking suprema in $|s_a^2-1|=|s_a-1|(s_a+1)$ gives
\[
          f\le \norm{\Gamma-I}_{\op}\le f(2+f).
\]
The fortieth power of the largest absolute eigenvalue is bounded by the sum of the fortieth powers. Jensen's inequality for $x\mapsto x^{40}$ therefore gives $(\E f)^{40}\le\E f^{40}\le\E\tr((\Gamma-I)^{40})$. Lemma~\ref{lem:forty} bounds the last quantity by $O(d^{-11/5})$ uniformly in $N$.
\end{observation}

We remove the singularity of radial normalisation before applying Gaussian concentration.

\begin{lemma}[Concentration after radial clipping]\label{blk:Clip}
In the range of Lemma~\ref{lem:grow}, the distortion $f$ of Observation~\ref{blk:Dist} exceeds $10^{-4}$ with probability $O(\e^{-cd})$.
\end{lemma}

\begin{proof}
We know $\E f=o(1)$ from Observation~\ref{blk:Dist}. To prove an exponentially small upper tail at $10^{-4}$, we need a Lipschitz constant of order $d^{-1/2}$ in~\eqref{eq:conc}. We will construct a function with this constant, bound the change in its mean, and then estimate the probability that the two functions differ.

The map $g_i\mapsto\widehat g_i$ has a singularity at zero. Replace $P_{g_i}$ in the formula for $f$ by $w_iw_i^\top-I_d/d$, where
\[
                 w_i=\frac{g_i}{\max(|g_i|,\sqrt d/2)}.
\]
Call the new function $f_*$. The vector $w_i$ is the nearest point in the closed unit ball to $2g_i/\sqrt d$. For projections $u,v$ of $x,y$ onto the ball, minimality along the segment from $u$ to $v$ gives $(x-u)\cdot(v-u)\le0$ and $(y-v)\cdot(u-v)\le0$. Adding yields $|u-v|^2\le(x-y)\cdot(u-v)$, so $|u-v|\le|x-y|$. Also
\[
 \norm{uu^\top-vv^\top}_{\mathrm F}
 \le \norm{(u-v)u^\top}_{\mathrm F}+\norm{v(u-v)^\top}_{\mathrm F}
 \le 2|u-v|.
\]
The reverse triangle inequality for each fixed $a$, followed by Cauchy--Schwarz for $(|a_i|)_i$ and $(|g_i-g'_i|)_i$, gives
\[
 |f_*(g)-f_*(g')|
 \le\frac4{\sqrt d}\sup_{|a|=1}\sum_i|a_i||g_i-g'_i|
 =\frac4{\sqrt d}\left(\sum_i|g_i-g'_i|^2\right)^{1/2}.
\]
The two functions agree except on a set of probability at most
\[
       N\Prob\{|g_1|^2<d/4\}\le N\e^{d/4}3^{-d/2},
\]
because $\E\e^{-|g_1|^2}=3^{-d/2}$ and the threshold for Markov's inequality is $\e^{-d/4}$. Each matrix column has Frobenius norm at most two, so $\sum_i|a_i|\le\sqrt N$ gives $f,f_*\le2\sqrt N+1$. Hence
\[
 |\E f_*-\E f|\le (4\sqrt N+2)N\e^{d/4}3^{-d/2}=o(1).
\]
By Observation~\ref{blk:Dist}, $\E f_*\le 10^{-4}/2$ for large $d$. Apply~\eqref{eq:conc} to $f_*$ with $L=4/\sqrt d$ and $t=10^{-4}/2$. The probability that $f_*>10^{-4}$ is $O(\e^{-cd})$. Adding the probability that some $|g_i|<\sqrt d/2$ proves the bound for $f$.
\end{proof}

The exponential exceptional probability absorbs the cost of taking a growing power.

\begin{proof}[Proof of Lemma~\ref{lem:grow}]\phantomsection\label{proof:grow}
Let $k=2\lfloor K/2\rfloor$ and $1\le N\le6d^{9/5}$. We must show that the expectation of $10^k\tr((\Gamma-I)^k)$ is $o(\e^{-K})$ uniformly in $N$. Since $k$ is even, the scaled trace is nonnegative and at most $N(10\norm{\Gamma-I}_{\op})^k$.

On $f\le10^{-4}$, Observation~\ref{blk:Dist} gives $10\norm{\Gamma-I}_{\op}\le10f(2+f)<\e^{-4}$. The contribution is at most $N\e^{-4k}$. Dividing by $\e^{-K}$ leaves at most $N\e^{-3K+4}=o(1)$, since $k\ge K-1$.

On $f>10^{-4}$, use positivity of the Gram matrix to bound $\norm{\Gamma}_{\op}\le\tr\Gamma=N(1-1/d)\le N$. Lemma~\ref{blk:Clip} bounds the probability of this event by $C\e^{-cd}$. The contribution divided by $\e^{-K}$ is at most
\[
 C\exp\{-cd+K+\log N+k\log(10(N+1))\}=o(1),
\]
because $N$ grows at most polynomially and $K\log d=o(d)$. Adding the two contributions proves the uniform estimate.
\end{proof}

\section{The translated list}\label{sec:translated}

Part~\ref{item:cover} of Lemma~\ref{prop:input} allows at most a proportion $d^{-4d}$ of residues to miss every good translate. We begin with a weaker estimate for one uniform residue, without using the vertical coordinates. We then expose the vertical coefficients one at a time. At each step the conditional mean of the new exceptional proportion equals the square of the old proportion.

\begin{observation}[Moments from exponential tails]\label{blk:Power}
For real $y$ and $r>0$ we have
\begin{equation}\label{eq:mgfmoment}
       |y|^r\le\left(\frac{r}{\e t}\right)^r
                       \big(\e^{ty}+\e^{-ty}\big)\qquad(t>0).
\end{equation}
The derivative of $u^r\e^{-tu}$ has the sign of $r-tu$ for $u>0$, so the maximum occurs at $u=r/t$. Substituting $u=|y|$ and using $\e^{t|y|}\le\e^{ty}+\e^{-ty}$ gives~\eqref{eq:mgfmoment}.
\end{observation}

We apply the moment bound to the two ways in which a residue can be bad.

\begin{lemma}[A random translated residue]\label{lem:translated}
For independent uniform $b$ and $x$,
\[
         \limsup_{p\to\infty}\Prob\{x\text{ is not good}\}=o(\e^{-K}).
\]
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:translated}, page~\pageref{proof:translated}.}
\end{lemma}

An even power detects a shortage of points, while a trace detects a large eigenvalue.

\begin{definition}[A test for a bad residue]\label{blk:Score}
Write $N=|\cT_x|$, $\Gamma=\Gamma_{\cT_x}$, $\mu=\tm$ and take $k$ as in Lemma~\ref{lem:grow}. Put
\[
          Z=\left(\frac{2(\mu-N)}{\mu}\right)^k+
                         10^k\tr((\Gamma-I)^k),
\]
with trace zero for the empty list. Both summands are nonnegative because $k$ is even. If $N<\mu/2$, the first summand exceeds one. If $\norm{\Gamma-I}_{\op}>1/10$, at least one eigenvalue has absolute value greater than $1/10$, so the second summand exceeds one. Thus $\ind_{\{x\text{ is not good}\}}\le\ind_{\cG^c}+\ind_{\cG}Z$, and the failure probability is at most
$\Prob(\cG^c)+\E[\ind_{\cG}Z]$.
\end{definition}

Grouping repeated indices turns both terms into sums over distinct rows.

\begin{lemma}[Expansion by equality patterns]\label{blk:Part}
For the score of Definition~\ref{blk:Score}, $\limsup_p|\E[\ind_{\cG} Z]-\ep Z|\le\e^{-cd}$ for some $c>0$.
\end{lemma}

\begin{proof}
The goal is to transfer the expectation of the score $Z$ on $\cG$ to the Poisson model. Lemma~\ref{lem:compare} applies to distinct rows, but a power of the count or a term of the trace may use one row several times. We must eliminate these repetitions without introducing an exponentially large coefficient sum.

To apply Lemma~\ref{lem:compare}, expand each power $N^s$ as a sum over $s$ positions. Group positions occupied by the same point, and order the blocks by first occurrence. For a partition with $q$ blocks the resulting term is $F_1$ on $q$ distinct points. Do the same with the trace, using the product of the corresponding entries as the function $f$. An edge within a block contributes $-1/d$. The functions are bounded by one and continuous away from the origin. There are at most $k^k$ partitions for each $s\le k$. Including the binomial coefficients and the factor $10^k$, the sum of absolute coefficients is at most
\[
                 k^k\big(2^k(1+1/\mu)^k+10^k\big)=\exp(o(d)).
\]
Each partition has $q\le k\le K$ blocks, and every translated row is ordinary. Thus Lemma~\ref{lem:compare} bounds the limiting error per test by $\e^{-cd}$. As $k\log k=o(d)$, multiplying by the coefficient sum leaves a bound $\e^{-c'd}$ with $c'>0$.
\end{proof}

It remains to bound the two terms under the Poisson law.

\begin{proof}[Proof of Lemma~\ref{lem:translated}]\phantomsection\label{proof:translated}
For uniform independent $b,x$, we must show that the upper limit in $p$ of the failure probability is $o(\e^{-K})$ as $n\to\infty$. By Definition~\ref{blk:Score}, the indicator of failure is bounded by $\ind_{\cG^c}+\ind_{\cG} Z$. Observation~\ref{blk:Sum} bounds the probability of $\cG^c$, and Lemma~\ref{blk:Part} transfers the second term. Thus
\[
 \limsup_{p\to\infty}\Prob\{x\text{ is not good}\}
 \le \ep Z+O(\e^{-cd}).
\]
Since $K=o(d)$, the error is $o(\e^{-K})$. We bound the two terms of $\ep Z$ separately under the Poisson law with mean $\mu=\tm$ and independent uniform directions conditional on $N$.

For $0<t\le1$ the Poisson series gives
\[
 \ep\e^{\pm t(N-\mu)}
 =\exp\{\mu(\e^{\pm t}-1\mp t)\}\le \exp(\mu t^2),
\]
since $\sum_{j\ge2}t^j/j!\le t^2(\e-2)$. Apply~\eqref{eq:mgfmoment} to $y=N-\mu$ with $r=k$ and $t=\sqrt{k/\mu}\le1$. Multiplying by $(2/\mu)^k$ gives
\[
 \ep\left|\frac{2(N-\mu)}{\mu}\right|^k
 \le 2\left(\frac{2k}{\e t\mu}\right)^k\e^{\mu t^2}
 =2(2\sqrt{k/\mu})^k=o(\e^{-K}),
\]
because $k/K\to1$ and $k/\mu\to0$.

The trace vanishes for $N=0$. For each $1\le N\le2\mu\le6d^{9/5}$, the conditional directions are independent and uniform. Lemma~\ref{lem:grow} bounds the conditional expectation of the scaled trace by $o(\e^{-K})$ uniformly, so averaging over this range preserves the bound. For $N>2\mu$, use $\log(N+1)-\log(2\mu+1)\le(N-2\mu)/(2\mu+1)$ and $(k+1)/(2\mu+1)\le1/2$ to obtain
\[
       (N+1)^{k+1}\le(2\mu+1)^{k+1}\exp((N-2\mu)/2).
\]
The scaled trace is at most $10^kN(N+1)^k$ since $\norm{\Gamma-I}_{\op}\le N+1$. Taking expectations and using $\ep\e^{(N-2\mu)/2}=\exp(\mu(\sqrt{\e}-2))$ bounds the contribution of $N>2\mu$ by
\[
         10^k(2\mu+1)^{k+1}\exp((\sqrt{\e}-2)\mu)=o(\e^{-K}).
\]
Indeed $\sqrt{\e}-2<0$ and $k\log d=o(\mu)$, so the exponential decay dominates both the prefactor and $\e^K$. The count term, the trace on $N\le2\mu$, the trace on $N>2\mu$ and the transfer error are each $o(\e^{-K})$, as required.
\end{proof}

Each fresh vertical coordinate lets us intersect the current exceptional set with a uniform translate of itself.

\begin{lemma}[Binary amplification]\label{blk:B}
With probability at least $3/4-o(1)$ the proportion of residues for which every binary choice fails is at most $d^{-4d}$.
\end{lemma}

\begin{proof}
For the same $b$ that defines all the good residues, we must bound the proportion of starting residues $x$ for which every $x+a\cdot\beta$ fails. We reveal the coordinates of $a$ in order. Each new coordinate provides a fresh independent translation of the current set of failures.

Let $D_0$ be the set of residues which are not good, and, writing $a=(a_1,\ldots,a_m)$, let
\[
      D_{i+1}=D_i\cap(D_i-a_{i+1}),\qquad
      X_i=\frac{|D_i|}{p},\qquad T_i=\exp\big(-K(3/2)^i\big).
\]
We claim that $x\in D_i$ exactly when $x+\sum_{j=1}^i\beta_ja_j\in D_0$ for every $\beta\in\{0,1\}^i$. At $i=0$ the only sum is zero. Assume the equivalence at $i<m$. The choices with $\beta_{i+1}=0$ require $x\in D_i$, and the choices with $\beta_{i+1}=1$ require $x+a_{i+1}\in D_i$. Their intersection is $D_{i+1}$.

For uniform $x$ independent of $b$, the conditional probability of $x\in D_0$ given $b$ equals $X_0$. Thus Lemma~\ref{lem:translated} implies $\E X_0\le T_0/4$ for large $n$ and then large $p$. Markov's inequality gives $\Prob(X_0>T_0)\le1/4$. At step $i<m$ we have
\[
             \E[X_{i+1}\mid b,a_1,\ldots,a_i]=X_i^2 ,
\]
since, conditional on $b,a_1,\ldots,a_i$, each $x\in D_i$ has probability $X_i$ of satisfying $x+a_{i+1}\in D_i$. On $X_i\le T_i$, conditional Markov at threshold $T_{i+1}=T_i^{3/2}$ bounds the next failure probability by $X_i^2/T_{i+1}\le T_i^{1/2}\le\e^{-K/2}$. A first failure occurs either at index zero or at one of the $m$ subsequent steps. Hence
\[
               \Prob\{X_m>T_m\}\le1/4+m\e^{-K/2}.
\]
Now $8\log_2(3/2)>3$, so $K(3/2)^m\ge4d\ell$ for all sufficiently large $n$. This gives Lemma~\ref{prop:input}\,\ref{item:cover} with probability at least $3/4-o(1)$. We shall use the very same $a$ and $b$ for the centred list.
\end{proof}

\section{The centred list}\label{sec:centred}

It remains to show that the centred list satisfies parts~\ref{item:size} and~\ref{item:shape} of Lemma~\ref{prop:input} with probability tending to one. The size and shell conditions require first moments. For the shape conditions we construct three nonnegative statistics, one for each possible failure. A bound on their capped sum will let us combine all three estimates with the translated-list result of Section~\ref{sec:translated}.

\begin{lemma}[Mass at a fixed label]\label{blk:Mass}
Fix $z\in\Z^m$ and $\tau\in\R$. In the centred congruence, before imposing the cutoff $s\le1+\delta$ or choosing signs, the limiting expected number of rows with $v\ne0$ and $s\le1+\tau/d$, with both signs of $v$ allowed, is
\begin{equation}\label{eq:mass}
        V\left(1+\frac{\tau-|z|^2}{d}\right)_+^{d/2}
                      \le V\exp((\tau-|z|^2)/2).
\end{equation} Here $t_+=\max(t,0)$.
\end{lemma}

\begin{proof}
Fix $z$ and $\tau$. The label fixes the vertical contribution $|z|^2/d$ to the squared length. We must count the nonzero horizontal points in the remaining ball, weighting each point by its probability of selection.

Put $R^2=1+(\tau-|z|^2)/d$. If the right hand side is nonpositive, no nonzero horizontal vector qualifies. Otherwise the allowed vectors satisfy $0<|\alpha v|\le R$. For fixed $d,z,\tau$, the bound $|v|\le R/\alpha=O_d(p^{1/d})$ ensures $v\ne0\bmod p$ for large $p$ and $d>1$. For each such vector the congruence imposes one nonzero linear equation on $(b,a)$, so the selection probability is $1/p$. The expected count is
\[
 \frac{V}{\kappa_d}\alpha^d\#\{v\in\Z^d:0<|\alpha v|\le R\}
 \longrightarrow \frac{V}{\kappa_d}\vol(B(0,R))=VR^d.
\]
The ball boundary and the omitted origin have measure zero. The inequality in~\eqref{eq:mass} uses $1+x\le\e^x$ with $x=(\tau-|z|^2)/d$.
\end{proof}

The loss from summing the labels is small because their weights decay quadratically in the exponent.

\begin{observation}[Summing over vertical labels]\label{blk:Labels}
In summing over labels we will repeatedly use
\begin{equation}\label{eq:theta}
       \sum_{z\in\Z^m}\e^{-c|z|^2}
       =\left(\sum_{j\in\Z}\e^{-cj^2}\right)^m=\ell^{O_c(1)}
               \qquad(c>0).
\end{equation}
With the same letters for the regions in the continuous model, put
$\mu_S=\eta(S)$, $\mu_B=\eta(B)$ and $\mu_j=\eta(\cU_j)$. The one-dimensional sum in~\eqref{eq:theta} is finite and $m=O(\log\ell)$, giving the stated power of $\ell$. Apply~\eqref{eq:mass} with $\tau=\ell/2$ for $S$, $\tau=1$ for $B$, and $\tau=j+1$ for $\cU_j$. Counting both signs gives an upper bound for each oriented list. Summing with~\eqref{eq:theta} at $c=1/2$ gives, for some fixed $A>0$,
\begin{equation}\label{eq:masses}
        \mu_S\le d^{7/4}\ell^A,\qquad
        \mu_B\le V\ell^A,\qquad
        \mu_j\le V\ell^A\e^{(j+1)/2}.
\end{equation} The masses on the left are the limiting expected sizes of the lists.
\end{observation}

First moments now control the counts as well as the exceptional horizontal lengths.

\begin{lemma}[Size and thin-shell bounds]\label{blk:C}
With probability $1-o(1)$, $b\ne0$ and the requirements of Lemma~\ref{prop:input}\,\ref{item:size} hold.
\end{lemma}

\begin{proof}
Part~\ref{item:size} has three requirements. We first bound the list sizes, then exclude rows in $S$ outside the prescribed shell, and finally rule out $b=0$ and short nonzero vertical rows. Each failure probability must tend to zero in the order of limits of Definition~\ref{blk:Limits}.

Choose $C>A+1$. Markov's inequality for $|S|,|B|$ and $|\cU_j|$ at the three thresholds in~\eqref{eq:count}, followed by~\eqref{eq:masses}, gives
\begin{align*}
 \limsup_p\Prob\{|S|>d^{9/5}\}&\le d^{-1/20}\ell^A,\\
 \limsup_p\Prob\{|B|>V\ell^C\}&\le\ell^{A-C},\\
 \limsup_p\Prob\{\exists j:\ |\cU_j|>\e^{3\ell+j+1}\}
 &\le V\ell^A\e^{-3\ell}\sum_{j\ge0}\e^{-(j+1)/2}.
\end{align*}
The union in the last line is finite before taking the limit in $p$ since $j\le d\delta$. All three bounds tend to zero as $d\to\infty$.

For $i\in S$ the upper bound on $|u_i|^2$ in~\eqref{eq:thin} is automatic. The upper limit of the expected number with $|z_i|^2>40\ell$ is at most
\[
           V\e^{\ell/4-10\ell}\sum_{z\in\Z^m}\e^{-|z|^2/4}=o(1).
\]
If instead $|u_i|^2\le1-8\ell/d$, the smaller of two ball volumes gives the bound
\[
 V\sum_{z\in\Z^m}\exp\big(\min(-4\ell,\ell/4-|z|^2/2)\big)
 \le d^{-3/8}\sum_{z\in\Z^m}\e^{-|z|^2/4}=o(1),
\]
where $\min(a,b)\le(a+b)/2$ gives the displayed exponent. Each forbidden count is a nonnegative integer, so the probability of a positive count is bounded by its mean. Finally $\Prob(b=0)=p^{-d}$. A purely vertical nonzero row has $0<|z|\le\sqrt{2d}$ and must satisfy $a\cdot z=0$. For $p>\sqrt{2d}$ each such $z$ is nonzero modulo $p$, giving probability $1/p$. Summing over the at most $(1+2\sqrt{2d})^m$ labels gives $o(1)$ for fixed $d$ as $p\to\infty$. The union bound now proves part~\ref{item:size}.
\end{proof}

To obtain the remaining shape conditions we measure their failures by three nonnegative quantities.

\begin{definition}[Three nonnegative statistics]\label{blk:Stats}
Put $r_j=40(1+j)$ and consider the quantities
\begin{align*}
 Z_1&=10^{40}\tr((\Gamma_S-I)^{40}),\\
 Z_2&=\#\left\{J\subseteq S: |J|\le K,\
          \left\|\sum_{i\in J}\widehat u_i\widehat u_i^\top\right\|_{\op}>21/20\right\},\\
 Z_3&=2\sum_{y\in\cU}\left(\frac{\ell^2Y_y}{1+j_y}\right)^{r_{j_y}} .
\end{align*}
The factor two counts both signs of the row being tested. The inner sum in $Y_y$ counts each sign pair once. In particular if we started with all of $B$ in~\eqref{eq:cross}, we would have to subtract $1-1/d$ exactly when $s_y\le1+1/d$, including equality.
\end{definition}

Capping their sum at one allows us to discard the entire exceptional event at its probability cost.

\begin{lemma}[The capped centred expectation]\label{lem:centred}
With the preceding conventions,
\begin{equation}\label{eq:capped}
         \lim_{n\to\infty}\limsup_{p\to\infty}
                \E\min(1,Z_1+Z_2+Z_3)=0.
\end{equation}
\par\smallskip\noindent\textnormal{We defer the proof to Section~\ref{sec:centred}, page~\pageref{proof:centred}.}
\end{lemma}

The comparison applies after we separate the common exceptional event from the three expectations.

\begin{observation}[One event for all three estimates]\label{blk:Split}
Any failure in part~\ref{item:shape} of Lemma~\ref{prop:input} makes the minimum equal to one. We estimate its expectation, including the part where it is less than one. By nonnegativity,
\begin{equation}\label{eq:split}
       \min(1,Z_1+Z_2+Z_3)\le
              \ind_{\cG^c}+\ind_{\cG}(Z_1+Z_2+Z_3).
\end{equation}
We use the same event $\cG$ of Section~\ref{sec:comparison} in all three calculations. Its complement has probability $o(1)$ by Lemma~\ref{lem:compare}.
\end{observation}

For the first expectation the fixed trace moment suffices.

\begin{lemma}[Centred Gram test]\label{blk:M}
The scaled Gram moment satisfies $\E[\ind_{\cG}Z_1]=o(1)$.
\end{lemma}

\begin{proof}
We need to show $\E[\ind_{\cG} Z_1]=o(1)$ for $Z_1=10^{40}\tr((\Gamma_S-I)^{40})$. We first transfer each term to the Poisson model, then use the cyclic word bound to control its integral.

Partition the forty positions of a trace word by equality of their row indices. Each partition with $q$ blocks gives an ordered sum over $q$ distinct rows of $S$, with the blocks ordered by first occurrence. All rows in $S$ are ordinary, $q\le40\le K$ for large $d$, and the product of matrix entries is bounded by one and continuous away from zero horizontal vectors. The boundary of $S$ has measure zero. Thus Lemma~\ref{lem:compare} applies to each partition. The number of partitions and the factor $10^{40}$ are independent of $d$, so the total transfer error is $o(1)$.

In~\eqref{eq:factorial}, the $q$ integrations contribute a mass factor $\mu_S^q$. The remaining directional expectation is the one in Lemma~\ref{blk:Word} by Observation~\ref{blk:Dir}. Hence
\[
 \ep Z_1\ll\sum_{q=1}^{40}\mu_S^q d^{-\max(40,2q-2)}
 \ll d^{-11/5}.
\]
Indeed, $\mu_S\le d^{7/4}\ell^A\le d^{9/5}$ for large $d$, so the exponent calculation in Lemma~\ref{lem:forty} applies. Adding the transfer error proves the claim.
\end{proof}

For the second we return to the original directions and test small sets of columns.

\begin{lemma}[Small sublists]\label{blk:N}
On the event $\cG$ the count of offending subsets satisfies $\E[\ind_{\cG}Z_2]=o(1)$.
\end{lemma}

\begin{proof}
We must bound $\E[\ind_{\cG}Z_2]$, where $Z_2$ counts subsets of at most $K$ protected directions violating~\eqref{eq:small}. We replace the indicator of a violation by a continuous function of the operator norm, then show that even the sum over ordered tuples tends to zero.

For a tuple of $q$ directions $\theta_i$ put $M=\norm{\sum_i\theta_i\theta_i^\top}_{\op}$. Use the continuous majorant
\[
              \varphi(M)=\min(1,50(M-1.03)_+).
\]
The function $\varphi$ equals one for $M>21/20$ because $50(1.05-1.03)=1$. We may overcount $Z_2$ by summing this function over ordered distinct tuples in $S$ for $1\le q\le K$. The integral for $q$ rows is $\mu_S^q$ times the mean of $\varphi(M)$ for independent uniform directions, by~\eqref{eq:factorial} and the sign invariance in Observation~\ref{blk:Dir}. To offset $\mu_S^q$, we will bound the probability that $M>1.03$ by $2\cdot9^q\e^{-cd}$. Let $X$ be a $d\times q$ matrix with independent standard Gaussian entries. Write $X_i$ for its $i$th column. The independent directions $X_i/|X_i|$ have the required distribution. We estimate the singular values of $X$ before normalising the columns.

For any fixed unit vector $v\in\R^q$, $U=|Xv|^2$ is the sum of $d$ independent squared standard Gaussians. Hence $\E\e^{tU}=(1-2t)^{-d/2}$ for $t<1/2$. For the event $U\ge d(1+\epsilon)$ take $t=\epsilon/(2(1+\epsilon))$. For $U\le d(1-\epsilon)$ take $t=-\epsilon/(2(1-\epsilon))$, so the exponential reverses the inequality. With $a=1+\epsilon$ and $a=1-\epsilon$, respectively, Markov's inequality at $\e^{tda}$ gives
\[
 \Prob\{\e^{tU}\ge\e^{tda}\}\le \e^{-tda}(1-2t)^{-d/2}
 =\exp\big(-d(a-1-\log a)/2\big).
\]
Take $\epsilon=1/200$. By Lemma~\ref{blk:Net} applied to $X^\top X/d-I$, an operator norm above $1/100$ forces $|U/d-1|>1/200$ at some net point. Summing both tails over at most $9^q$ points gives
\[
      \Prob\{\norm{X^\top X/d-I}_{\op}>1/100\}\le2\cdot9^q\e^{-cd}.
\]
Outside this event the squared column lengths are at least $0.99d$ and $\norm{X}_{\op}^2\le1.01d$. Let $D$ be the diagonal matrix with entries $|X_i|^{-1}$. Then $XD$ has columns $\theta_i=X_i/|X_i|$, so
\[
 M=\norm{(XD)(XD)^\top}_{\op}
 \le\norm X_{\op}^2\norm D_{\op}^2
 \le 1.01/0.99<1.03.
\] Thus $\varphi(M)=0$ outside the exceptional event. On that event $\varphi(M)\le1$. Each test involves $q\le K$ ordinary rows, is bounded by one and has discontinuities only on null boundaries or at zero. Applying Lemma~\ref{lem:compare} to each $q$ gives
\[
       \limsup_{p\to\infty}\E[\ind_{\cG}Z_2]
           \le \sum_{q=1}^K\left(2(9\mu_S)^q\e^{-cd}+\e^{-c'd}\right)=o(1)
\]
since $K\log d=o(d)$.
\end{proof}

In the third expectation all but the row being tested belong to the innermost list.

\begin{lemma}[Transfer with a distinguished row]\label{blk:Cross}
The signed comparison gives $\E[\ind_{\cG}Z_3]=\ep Z_3+o(1)$.
\end{lemma}

\begin{proof}
We must compare the expectation of $Z_3$ on $\cG$ with the Poisson expectation. Each summand tests a row $y$ against the innermost list $B$. Lemma~\ref{lem:compare} allows only one exceptional row per tuple and at most $K$ distinct rows. We check both restrictions before summing the comparison errors.

Fix a band $j$, and write $r=r_j$. Expand the power of $Y_y$ by grouping its $r$ positions into blocks of equal indices. A term with $q$ blocks is a sum over $q+1$ distinct rows, the first in $\cU_j$ and the rest in $B$. Only the first can be exceptional. The fact that $y$ is omitted from the inner sum is used here. Each product is bounded in absolute value by one. All the restrictions on the regions have boundaries of measure zero. Moreover
\[
        j\le d/\ell^3,\qquad r_j+1\le K
\]
for large enough $d$. There are at most $r^r$ partitions. Thus the sum of the absolute coefficients over all bands is at most
\[
       2\sum_{0\le j\le d/\ell^3}(\ell^2 r_j)^{r_j}
                       =\exp(o(d)).
\]
Lemma~\ref{lem:compare} now gives $\E[\ind_{\cG}Z_3]=\ep Z_3+o(1)$ in the sense of Section~\ref{sec:comparison}. The comparison is made with the signs of the individual products intact.
\end{proof}

In the reference integral we may therefore fix the distinguished direction and average over its companions.

\begin{observation}[The marked Poisson sum]\label{blk:Mark}
Fix the band $j$ in Lemma~\ref{blk:Cross} and put $r=r_j$. In~\eqref{eq:factorial} integrate first in the $q$ ordinary variables, keeping the first direction $w$ fixed. The resulting sum over partitions is exactly the $r$th moment of
\[
          Y=\sum_{i=1}^{N_B} W_i,\qquad
          W_i=(w\cdot\theta_i)^2-1/d ,
\]
where $N_B$ is Poisson of mean $\mu_B$ and the $\theta_i$ are independent uniform directions, independent of $N_B$. Indeed expansion of this moment gives the same partitions and a factor $\mu_B^q$ for the $q$ blocks. Even when the first point lies in $B$, requiring the other points to differ from it costs nothing in these integrals, since $\eta$ has no atoms. Rotational invariance makes the law of $Y$ independent of $w$. Integration over the first point therefore contributes the factor $\mu_j$. Since $r_j$ is even, $\E Y^{r_j}=\norm Y_{L^{r_j}}^{r_j}$, giving
\begin{equation}\label{eq:crossref}
                \ep Z_3=2\sum_j\mu_j
             \left(\frac{\ell^2\norm Y_{L^{r_j}}}{1+j}\right)^{r_j}.
\end{equation}
\end{observation}

The centring of each mark removes the linear term in the logarithm of the moment generating function.

\begin{lemma}[A compound Poisson moment bound]\label{blk:Moment}
For the sum $Y$ of Observation~\ref{blk:Mark} and $r\ge 2$, $\norm Y_{L^r}\ll(r+\sqrt{r\mu_B})/d$.
\end{lemma}

\begin{proof}
For $r\ge2$ we need a bound for the $L^r$ norm of the sum of $N_B$ centred marks. We first bound the exponential moment of one mark, then average over the Poisson count. The exponential moment estimate must hold for both signs of the parameter to control $|Y|^r$.

By~\eqref{eq:sphere} at $r=1$, $\E W_i=0$. For integers $a\ge2$, convexity and~\eqref{eq:sphere} at $r=a$ give
\[
 \E|W_i|^a\le 2^{a-1}\big(\E(w\cdot\theta_i)^{2a}+d^{-a}\big)
 \le 2^{a-1}((2a-1)!!+1)d^{-a}\le a!(4/d)^a,
\]
using $(2a-1)!!\le2^aa!$. Conditional on $N_B=n$, independence gives $\E(\e^{tY}\mid N_B=n)=(\E\e^{tW_1})^n$. Summing the Poisson series and dropping the zero linear term in the Taylor expansion yields, for $|t|\le d/8$,
\[
 \log\E\e^{tY}
    =\mu_B(\E\e^{tW_1}-1)
    \le\mu_B\sum_{a\ge2}(4|t|/d)^a
    \le32\mu_Bt^2/d^2 .
\]
For $\mu_B=0$ the sum $Y$ vanishes almost surely. For $\mu_B>0$ choose
\[
 t=\min\left\{\frac d8,d\sqrt{\frac{r}{32\mu_B}}\right\}.
\] Both $\E\e^{tY}$ and $\E\e^{-tY}$ are at most $\e^r$. Taking expectations in~\eqref{eq:mgfmoment} with $y=Y$ gives $\E|Y|^r\le2(r/(\e t))^r\e^r$. Taking $r$th roots and substituting $1/t=\max(8,\sqrt{32\mu_B/r})/d$ yields
\[
            \norm Y_{L^r}\le 2r/t\ll (r+\sqrt{r\mu_B})/d .
\]
\end{proof}

The increasing moment order compensates for the increasing number of rows in each band.

\begin{lemma}[Summing the bands]\label{blk:Y}
The sum over all bands satisfies $\E[\ind_{\cG}Z_3]=o(1)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{blk:Cross}, it suffices to show $\ep Z_3=o(1)$. Formula~\eqref{eq:crossref} expresses this expectation as a sum over bands. For each $j$ we need the $r_j$th power of the normalised moment to dominate the growth of the mass $\mu_j$.

Combine Lemma~\ref{blk:Moment} with $r_j=40(1+j)$. Thus, uniformly in $j$, by~\eqref{eq:masses},
\[
        \frac{\ell^2\norm Y_{L^{r_j}}}{1+j}
        \ll \frac{\ell^2}d\left(1+\sqrt{\frac{\mu_B}{1+j}}\right)
        \le d^{-1/5}
\]
for large $d$, because $\ell^2\sqrt{\mu_B}/d\le d^{-1/4}\ell^{2+A/2}=o(d^{-1/5})$. Raising to $r_j=40(1+j)$ contributes $d^{-8(1+j)}$. Using the bound for $\mu_j$ in~\eqref{eq:crossref} gives
\[
        \ep Z_3\le 2V\ell^A\sum_{j\ge0}\e^{(j+1)/2}d^{-8(j+1)}=o(1).
\]
Apply Lemma~\ref{blk:Cross} to transfer this estimate back to the sampled rows.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:centred}]\phantomsection\label{proof:centred}
Our target is the iterated limit in~\eqref{eq:capped}. On $\cG^c$ the cap bounds the integrand by one. On $\cG$ we may drop the cap since all three statistics are nonnegative. Taking expectations in~\eqref{eq:split} gives
\[
 0\le \E\min(1,Z_1+Z_2+Z_3)
 \le \Prob(\cG^c)+\sum_{i=1}^3\E[\ind_{\cG}Z_i].
\]
The probability on the right has upper limit at most $\e^{-cd}$ as $p\to\infty$ by Observation~\ref{blk:Sum}. Lemmas~\ref{blk:M}, \ref{blk:N} and~\ref{blk:Y} show that the upper limits of the terms for $Z_1,Z_2,Z_3$, respectively, tend to zero as $n\to\infty$. The same order of limits on the left gives zero.
\end{proof}

\clearpage

\begin{proof}[Proof of Lemma~\ref{prop:input}]\phantomsection\label{proof:input}
We seek one pair $(b,a)$ that satisfies all three parts of Lemma~\ref{prop:input}. The first two parts concern the centred list, and the third concerns all translated lists together. We will show that the probability of success in the third part exceeds the sum of the two failure probabilities in parts (i) and (ii).

Choose $b$ and $a$ uniformly and independently. Let $E_i$ denote the event that condition $i$ holds, including $b\ne0$ in $E_1$. Lemma~\ref{blk:C} gives $\Prob(E_1^c)=o(1)$. On $E_2^c$ one of the following occurs. An eigenvalue of $\Gamma_S-I$ has absolute value greater than $1/10$, a sublist is counted by $Z_2$, or a summand of $Z_3$ exceeds one. In each case $Z_1+Z_2+Z_3\ge1$, since the powers are even. Hence Lemma~\ref{lem:centred} gives
\[
 \Prob(E_2^c)\le\E\min(1,Z_1+Z_2+Z_3)=o(1).
\]
Lemma~\ref{blk:B} gives $\Prob(E_3)\ge3/4-o(1)$. Thus
\[
 \Prob(E_1\cap E_2\cap E_3)
 \ge\Prob(E_3)-\Prob(E_1^c)-\Prob(E_2^c)
 \ge 3/4-o(1).
\]
This is positive for every sufficiently large $n$ and then every sufficiently large prime $p$ depending on $n$. A single pair $(b,a)$ therefore satisfies all three conditions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]\phantomsection\label{proof:main}
We must choose one subgroup $\Lambda$ before the target point $x$ is specified. Fix $n$ above the absolute thresholds in Lemmas~\ref{prop:input} and~\ref{blk:F}. For this $n$, the mesh $\alpha=(\kappa_d/(pV))^{1/d}$ tends to zero through the primes. Choose $p$ large enough for Lemma~\ref{prop:input} and for $\sqrt d\,\alpha\le d^{-2}$.

Fix a single pair $(b,a)$ satisfying all three conditions of Lemma~\ref{prop:input}. Lemma~\ref{blk:Avg} supplies a form satisfying separation and the bound on missed residues. Lemma~\ref{blk:F} then gives
\[
 \Lambda=Q^{1/2}L_0,\qquad R(\Lambda)<1<\lambda_1(\Lambda).
\]
The image of the additive lattice $L_0$ under the linear map $Q^{1/2}$ is a $\Z$-submodule of $\R^n$. Every nonzero $v\in\Lambda$ satisfies $|v|\ge\lambda_1(\Lambda)>1$. For any $x\in\R^n$, a nearest point $v\in\Lambda$ satisfies $|x-v|\le R(\Lambda)<1$. These are the two required inequalities for the same $\Lambda$ in every sufficiently large dimension.
\end{proof}

\clearpage
\appendix

\section{The formal statement}\label{sec:lean}

We compare Theorem~\ref{thm:main} with its Lean statement.

\begin{remark}[The formal theorem]\label{blk:Lean}
In \key{LatticeUnsaturation.lean}, namespace \key{LU}, the declarations read
\begin{alltt}\small
def MainTheorem : Prop :=
  ∃ N : ℕ, ∀ n ≥ N,
    ∃ Λ : Submodule ℤ (EuclideanSpace ℝ (Fin n)),
      (∀ v ∈ Λ, v ≠ 0 → 1 < ‖v‖) ∧
      (∀ x : EuclideanSpace ℝ (Fin n), ∃ v ∈ Λ, dist x v < 1)

theorem main\_theorem : MainTheorem :=
  main\_of\_centred\_moment Grid.centred\_moment
\end{alltt}

Both formulations choose $\Lambda$ before $x$ and use strict inequalities.
\end{remark}

\begin{remark}[Equivalent formulations in Lean]\label{blk:Equiv}
The three declarations in the namespace \key{LU} correspond to the following conclusions.
\begin{center}
\begin{tabular}{@{}ll@{}}
\key{strict\_examples} & $R(\Lambda)<1<\lambda_1(\Lambda)$\\
\key{normalized\_examples} & $R(\Lambda)<1=\lambda_1(\Lambda)$\\
\key{saturated\_examples} & Existence of a saturated packing
\end{tabular}
\end{center}
\end{remark}

\begin{remark}[Scope of the formal estimates]\label{blk:Scope}
Lean verifies Theorem~1.1 through \key{Paper.main\_from\_tests} without additional hypotheses. Its dependency graph contains 2,309 project declarations, including generated helpers. The Lean axiom check also follows dependencies in imported libraries. The declaration \key{Paper.saturation\_checked} proves Theorem~1.2, including the criterion for each positive dimension.

The formal proof of Lemma~7.5 establishes convergence in the stated order of limits. The main theorem uses the resulting eventual bound $1/32$ in~\eqref{eq:capped}. The formal covering argument uses disjoint patches. Section~\ref{sec:geometry} averages over missed residues. Consequently, verification of the main theorem does not establish every intermediate assertion in the paper.

The reader links 70 mathematical blocks to their verification records. Of the 65 distinct propositions in the statement file, 25 have checked proofs and 40 remain unproved in this formalisation. Several blocks share a proposition, and a single block may contain several propositions.

\smallskip
\noindent\textit{Proved (24).} 1.1, 1.2, 2.3, 2.4, 2.5, 2.7, 2.8, 3.7, 3.8, 5.4, 5.5, 5.6, 5.7, 5.8, 6.1, 7.4, 7.5, 7.6, 7.7, 7.8, 7.12, A.1, A.2, A.3.

\noindent\textit{Definitions (6).} 2.1, 2.6, 4.1, 4.3, 4.4, 4.6.

\noindent\textit{Conditional (1).} Lemma~2.9 still requires the counting and binary translation estimates.

\noindent\textit{Exposition (2).} 4.2, A.4.

\noindent\textit{Partial (37).} 2.2, 2.10, 3.1, 3.2, 3.3, 3.4, 3.5, 3.6, 3.9, 3.10, 3.11, 3.12, 3.13, 4.5, 4.7, 4.8, 4.9, 4.10, 4.11, 4.12, 4.13, 4.14, 4.15, 4.16, 5.1, 5.2, 5.3, 6.2, 6.3, 6.4, 6.5, 7.1, 7.2, 7.3, 7.9, 7.10, 7.11. For example, Lean checks the trace obstruction in Remark~2.10. The dimension formula in the same remark remains unproved in the formalisation.
\end{remark}

\begin{remark}[Axioms and source digest]\label{blk:Audit}
Lean 4.21.0 reports only \key{propext}, \key{Classical.choice} and \key{Quot.sound} for \key{LU.main\_theorem}, \key{Paper.main\_from\_tests} and \key{Paper.saturation\_checked}. The following SHA-256 digest identifies the original file \key{LatticeUnsaturation.lean}. The modular project has a separate manifest.
\begin{Verbatim}[fontsize=\small]
13d842e3c19cfed395a316b338b89c05676e253b9a43bc12277fc60ff17bd5e4
\end{Verbatim}
\end{remark}


\begin{thebibliography}{9}

\bibitem{Butler}
G.~J. Butler,
\href{https://doi.org/10.1112/plms/s3-25.4.721}{Simultaneous packing and covering in Euclidean space},
\emph{Proc. London Math. Soc.} (3) \textbf{25} (1972), 721--735.

\bibitem{Cohn}
H.~Cohn,
\href{https://arxiv.org/abs/1003.3053}{Order and disorder in energy minimization},
\emph{Proceedings of the International Congress of Mathematicians, Hyderabad 2010}, vol.~IV, Hindustan Book Agency, New Delhi, 2010, 2416--2443.

\bibitem{Klartag}
B.~Klartag,
\href{https://doi.org/10.1007/s00222-026-01412-w}{Lattice packing of spheres in high dimensions using a stochastically evolving ellipsoid},
\emph{Invent. Math.} \textbf{244} (2026), 1251--1279.

\bibitem{LiLiu}
H.~Li and X.~Liu,
Nearly linear lattice coverings of arbitrary convex bodies,
preprint (2026), \href{https://arxiv.org/abs/2607.28429}{arXiv:2607.28429}.

\bibitem{RogersMean}
C.~A. Rogers,
Mean values over the space of lattices,
\emph{Acta Math.} \textbf{94} (1955), 249--287.

\bibitem{RogersCover}
C.~A. Rogers,
\href{https://doi.org/10.1112/S002557930000190X}{Lattice coverings of space},
\emph{Mathematika} \textbf{6} (1959), 33--39.

\bibitem{SV}
A.~Schürmann and F.~Vallentin,
\href{https://arxiv.org/abs/math/0403272}{Computational approaches to lattice packing and covering problems},
\emph{Discrete Comput. Geom.} \textbf{35} (2006), 73--116.

\end{thebibliography}
\end{document}